\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,enumitem,array,longtable}
\usepackage[table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\definecolor{comp}{HTML}{257DE0}
\definecolor{tmpl}{HTML}{F47230}
\definecolor{grn}{HTML}{00B894}
\definecolor{undec}{HTML}{D9D9D9}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{numerics}{Numerical illustration}
\newcommand{\E}{\mathbb{E}}

\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\Gs}{{G^{*}}}
\newcommand{\lseq}{\ell_{\mathrm{seq}}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\scope}{\paragraph{Scope.}}
\setlist{itemsep=2pt,topsep=3pt}
\let\oldus\_\renewcommand{\_}{\oldus\allowbreak}
\title{\textbf{The Thermodynamic Cost of Heredity}}
\author{}
\date{7 December 2026}

\hypersetup{pdftitle={The Thermodynamic Cost of Heredity},pdfauthor={}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
Building on the compositional genomes proposed by Segr\'e, Ben-Eli and Lancet (2000), we ask when
copying a sequence costs less free energy than passing the same information through molecular
composition over successive divisions. The two candidate architectures are a
\emph{compositional} memory, in which a dividing compartment remembers a bit by keeping an excess of
one of two interconverting molecules, and a \emph{sequence} memory, in which information sits in the
order of monomers along a covalent strand. We price both in free energy, under the same microscopically
reversible chemistry, the same fuel bath and the same requirement that the information survive many
divisions. The jump log-rate ratios give the medium entropy produced along a path: it equals
$\ln b$ times the net fuel consumed plus the change in log reference weight, where $b$ is the
fuel-to-waste activity ratio. Total entropy production also includes the initial minus final
log marginal probability of the visited states.

Five results follow.
(i)~\emph{Composition pays to grow, and pays more the slower it grows.} A compartment that keeps its
bit while growing at rate $\lambda$ also burns fuel at a housekeeping rate $\eta>0$ per resident
molecule, so it spends $1+\eta/\lambda$ fuel molecules per inherited molecule, without bound as
$\lambda\to0$. It needs a drive $b>2$, and its work per inherited molecule has exactly one minimizing
growth rate. Keeping a $k$-bit word for $T$ divisions at risk $0<\delta\le1/2$ needs at least
$\tfrac12[\log_2(kT/(-\ln(1-\delta)))-1/k]$ molecules per bit.
(ii)~\emph{Sequence copying is free in the slow limit, but accuracy is not.} The dissipation per
copied monomer vanishes as copying slows, but one copying step can never beat the elementary
specificity $s_0$. A proofreading stage driven by the same bath has a sharp gain cap,
$\Gs=\bigl((1+\sqrt{s_0b})/(\sqrt{s_0}+\sqrt b)\bigr)^2\le\min(s_0,b)$. If stages compose
multiplicatively, reaching target odds $X$ costs at least $\ln(X/s_0)/\kappa$ units of $k_BT$ per
kept monomer, with $\kappa=(\sqrt{s_0}-1)/(\sqrt{s_0}+1)$, however close to equilibrium the bath is:
the number of stages diverges as $b\to1$, but their total work does not vanish.
(iii)~\emph{Neutral transmission over long horizons.} From a fixed-time return estimate for
prepared compartments, we construct a policy that transmits the word through $T$ divisions at
fixed risk for at most $C\ln T$ work per bit per division. A neutral discard template with
independent copying errors and one fuel paid per attempt eventually costs more at the same risk.
Under selection a separate, one-copy fidelity target suffices at odds independent of $T$.
(iv)~\emph{Idle time is the forcing variable.} Any reversible network that holds a bit as an excess
among $n$ molecules of two forms interconverting at rate $\ell$, at contrast $r$, must dissipate at
least $2\ell nr\artanh r$ per unit time, and a simple pump approaches this floor. A covalent strand
pays nothing until a bond breaks, so long idle times force the switch to sequence, while fragile
strands make composition cheaper again beyond a word length roughly proportional to the ratio of the
interconversion rate to the strand breakage rate.
(v)~\emph{Laboratory translation.} We give the dictionary to real systems (2 bits per nucleotide,
three mismatch competitors), worked numbers for nonenzymatic RNA copying, a polymerase ribozyme and
carbodiimide-fueled droplets, and six measurements that could refute the theory.

Every numbered theorem, proposition and corollary is machine-checked in Lean~4
(Appendix~G). Steps that need a stochastic limit are stated as remarks or explicit
hypotheses, and all decimal values are numerical illustrations.
\end{abstract}

\section{Introduction}\label{sec:intro}

Every living cell stores its heritable information as a sequence of monomers in a covalent polymer.
Long before such polymers could be copied well, chemistry could already store information another
way: as \emph{composition}. A compartment that holds more of molecule $X$ than of its mirror partner
$Y$, and whose autocatalysis passes that excess to its daughters, carries one bit. Compositional
heredity of this kind has been proposed many times as a precursor of
genetics~\cite{Segre2000,Vasas2010}. It is natural to ask whether thermodynamics alone explains why
sequence took over~\cite{Eigen1971,England2013}.

Thermodynamics has a precise answer for computation: erasing a bit costs at least $k_BT\ln2$, and
copying can in principle be done reversibly~\cite{Landauer1961,Bennett1982}. For biochemical copying,
there is a large literature on the trade-off between speed, accuracy and dissipation, from Hopfield
and Ninio's kinetic proofreading~\cite{Hopfield1974,Ninio1975} to modern stochastic
thermodynamics~\cite{Bennett1979,Ehrenberg1984,Andrieux2008,Murugan2012,Sartori2013,Sartori2015,Ouldridge2017,Seifert2012}.
Those results price \emph{one} architecture at a time. Here we put composition and sequence on the
same footing: the same reversible chemistry, the same fuel bath, and the same heredity requirement.
We then ask in which regimes each is cheaper, and why.

\begin{figure}[t]\centering
\begin{tikzpicture}[font=\small,>={Stealth[length=2.2mm]},
  box/.style={draw=black!55,rounded corners=3pt,align=center,inner sep=5pt,line width=0.6pt}]
\node[box,fill=black!4,text width=7.2cm] (bath) at (0,0)
  {\textbf{Fuel bath}: activated monomer $F$ against waste $W$, activity ratio $b$\\
   free energy $k_BT\ln b$ per fuel molecule};
\node[box,fill=comp!10,text width=4.6cm] (comp) at (-5.05,-2.55)
  {\textbf{Composition}\\[1pt]
   $F+X\rightleftharpoons2X$,\ \ $F+Y\rightleftharpoons2Y$\\
   $X+Y\rightleftharpoons2W$,\ \ $X\rightleftharpoons Y$ (rate $\ell$)\\[1pt]
   \emph{bit = excess of $X$ over $Y$}};
\node[box,fill=tmpl!10,text width=4.6cm] (tmpl) at (5.05,-2.55)
  {\textbf{Sequence (template)}\\[1pt]
   monomers join at the strand tip\\
   proofreading discards to $W$\\[1pt]
   \emph{bit = bond pattern};\ breaks at rate $\lseq$};
\node[box,fill=white,text width=3.7cm] (ledger) at (0,-2.55)
  {\textbf{One ledger}\\[2pt]
   $\Sigma_{\rm med}=(\ln b)\,J_F+\Delta\ln\Pi$\\[1pt]
   $J_F=\Delta B+J_W$};
\node[box,fill=black!4,text width=3.4cm] (waste) at (0,-4.85) {\textbf{Waste} $W$};
\draw[->,line width=0.7pt] (bath.south west)++(0.9,0) -- (comp.north);
\draw[->,line width=0.7pt] (bath.south east)++(-0.9,0) -- (tmpl.north);
\draw[->,line width=0.7pt] (comp.south) -- (waste.west);
\draw[->,line width=0.7pt] (tmpl.south) -- (waste.east);
\draw[densely dotted,black!50] (comp.east) -- (ledger.west);
\draw[densely dotted,black!50] (tmpl.west) -- (ledger.east);
\def\bx{-3.1}\def\bw{10.2}
\node[anchor=east,align=right,font=\footnotesize] at (\bx-0.15,-6.25) {idle time $\tau$\\(stable strands)};
\fill[undec] (\bx,-6.55) rectangle ++(3.4,0.6);
\fill[tmpl!75] (\bx+3.4,-6.55) rectangle ++(\bw-3.4,0.6);
\node[font=\footnotesize] at (\bx+1.7,-6.25) {undecided};
\node[font=\footnotesize,text=white] at (\bx+6.8,-6.25) {\textbf{template forced} beyond $\tau^*$};
\node[anchor=east,align=right,font=\footnotesize] at (\bx-0.15,-7.15) {word length $k$\\(fragile strands)};
\fill[undec] (\bx,-7.45) rectangle ++(4.6,0.6);
\fill[comp!80] (\bx+4.6,-7.45) rectangle ++(\bw-4.6,0.6);
\node[font=\footnotesize] at (\bx+2.3,-7.15) {undecided};
\node[font=\footnotesize,text=white] at (\bx+7.4,-7.15) {\textbf{composition again} beyond $k_{\rm rev}$};
\node[anchor=east,align=right,font=\footnotesize] at (\bx-0.15,-8.05) {neutral horizon $T$\\(growth only)};
\fill[undec] (\bx,-8.35) rectangle ++(6.0,0.6);
\fill[comp!80] (\bx+6.0,-8.35) rectangle ++(\bw-6.0,0.6);
\node[font=\footnotesize] at (\bx+3.0,-8.05) {constant-factor race};
\node[font=\footnotesize,text=white] at (\bx+8.1,-8.05) {\textbf{composition} ($T\gtrsim10^{9}$)};
\node[anchor=east,align=right,font=\footnotesize] at (\bx-0.15,-8.95) {horizon $T$\\(with selection)};
\fill[undec] (\bx,-9.25) rectangle ++(0.9,0.6);
\fill[tmpl!75] (\bx+0.9,-9.25) rectangle ++(\bw-0.9,0.6);
\node[font=\footnotesize,text=white] at (\bx+5.5,-8.95) {\textbf{linked template} (after $T\approx34$ divisions)};
\end{tikzpicture}
\caption{\textbf{The comparison in one picture.} Both architectures draw on the same fuel bath and
shed the same waste. The medium entropy $\Sigma_{\rm med}$ equals $\ln b$ times the net fuel $J_F$
plus the change in log reference weight (Theorem~\ref{thm:ledger}). The fuel
splits into new material $\Delta B$ and waste $J_W$. The bars summarize who is cheaper along the
variables that decide the contest, at the benchmark parameters of Sections~\ref{sec:horizon}
and~\ref{sec:famine}. Orange means sequence, blue means composition, and gray means the bounds do
not decide.}\label{fig:schematic}
\end{figure}

\paragraph{The answer in brief.} Composition is a \emph{flux} memory. Its bit is a population
excess, which interconversion erodes all the time, so it must be paid for continuously. Sequence is a
\emph{bond} memory: once made, it costs nothing to keep until the strand breaks. During growth the two
costs differ only by constant factors. Both are logarithmic in the number of bits, divisions and the
risk tolerated, so word length alone never forces the switch. The switch is forced by \emph{time
without growth} (idle or famine time) and by \emph{selection}, which removes the template's need to
be perfect over long horizons. It is limited by strand fragility, which sets a genome-length ceiling
beyond which composition wins again. Figure~\ref{fig:schematic} summarizes the picture.

\begin{table}[t]\centering\small
\begin{tabular}{@{}p{3.6cm}p{8.4cm}l@{}}\toprule
Question & Answer & Where\\\midrule
One ledger for both? & Medium entropy $=(\ln b)J_F+\Delta\ln\Pi$; net fuel $=$ new material $+$ net waste & Thm~\ref{thm:ledger}\\
Cost of compositional growth & $1+\eta/\lambda$ fuel per molecule; drive $b>2$; one optimal growth rate; at least $M_{\min}$ molecules per bit (numerically: floor $2.2$--$4.4\,k_BT$, mission $\approx(w/2)\log_2(kT/\delta)$ per bit per division) & Thms~\ref{thm:comp}--\ref{thm:mission}\\
Cost of copying & free as speed $\to0$; odds never above $s_0$; abortion exponential in length & Thm~\ref{thm:template}\\
Cost of accuracy & per-stage cap $\Gs\le\min(s_0,b)$; work $\ge\ln(X/s_0)/\kappa$ per monomer for any $b$ & Thms~\ref{thm:cap}--\ref{thm:floor}\\
Does length force the switch? & Numerically no: constant factors only during growth & Table~\ref{tab:growth}\\
Horizon & neutral: template work bound outgrows every $C\log T$; selected: odds needed independent of $T$ & Thm~\ref{thm:horizon}\\
What forces the switch? & idle time: a held compositional bit dissipates $\ge2\ell nr\artanh r$ per unit time & Thm~\ref{thm:hk}\\
Limits of sequence & fragile strands: composition wins again beyond $k_{\rm rev}\propto\ell/\lseq$ & Prop.~\ref{prop:regimes}\\
Laboratory numbers & 2 bits/nt; three worked systems; six falsifiers & Section~\ref{sec:lab}\\\bottomrule
\end{tabular}
\caption{Results at a glance.}\label{tab:glance}
\end{table}

\paragraph{What is new.} We are not aware of earlier statements of the common ledger or of the
side-by-side pricing, nor of the universal holding floor for compositional memories (Theorem~\ref{thm:hk}) and the
\emph{sharp} per-stage proofreading cap at finite fuel affinity (Theorem~\ref{thm:cap}). The cap has a
consequence we did not expect: near equilibrium the \emph{number} of proofreading stages diverges,
but their total \emph{work} does not. It stays above a floor fixed by the specificity alone
(Theorem~\ref{thm:floor}). Also new are the kinetic proofreading tax (Theorem~\ref{thm:tax}), the
horizon dichotomy (Theorem~\ref{thm:horizon}) and the genome-length ceiling
(Proposition~\ref{prop:regimes}). We have not made an exhaustive literature search, so these
statements of novelty refer only to the work cited here. Classical ingredients, credited where used, are Bennett's tail law
for copolymers~\cite{Bennett1979}, the specificity limit of single-step
copying~\cite{Hopfield1974,Sartori2013}, Schnakenberg's network decomposition~\cite{Schnakenberg1976},
Eigen's error threshold~\cite{Eigen1971} and Kurtz's law of large numbers~\cite{Kurtz1971}.

\paragraph{Organization.} Section~\ref{sec:ledger} sets up both models and the ledger that prices
them in one currency. Section~\ref{sec:composition} prices compositional growth: the slow-growth
divergence, the drive floor and the number of molecules a word needs. Section~\ref{sec:templates}
prices template copying without proofreading, and Section~\ref{sec:proofreading} adds proofreading
stages driven by the same bath, which gives the sharp stage cap and the near-equilibrium work floor.
Section~\ref{sec:horizon} compares long horizons with and without selection.
Section~\ref{sec:famine} derives the holding floor for idle time and the genome-length ceiling set by
strand fragility, and Section~\ref{sec:lab} translates the bounds into laboratory units for three
experimental systems. Section~\ref{sec:discussion} discusses what the results mean for the origin of
genetics.

Every numbered theorem, proposition and corollary is machine-checked in Lean~4 (101 declarations;
Appendix~G). The steps that connect these exact statements to the stochastic processes,
namely the large-copy-number (fluid) limit, optional stopping at unbounded division times and
Bennett's tail law for copolymers, are stated as remarks or hypotheses. Appendices~A
to~E give the proofs. Appendix~F gives the simulation methods, side
results that change no conclusion, and natural conjectures that turned out to be false.

\scope Everything below is a theorem about stated models: a specific compositional network, a
specific template copolymer, and discard-type proofreading. The holding floor is the exception; it
needs only ``two forms that interconvert''. Each theorem is stated for the explicit rates, weights,
currents or path laws that the model supplies, and is machine-checked in that form. Where the
connection to the stochastic process needs a limit or an argument that is not formalized, we state it
as a remark or as a hypothesis. Numbers are given at one benchmark parameter set. Where a
conclusion depends on an assumption or a bound is not tight, we say so, and Section~\ref{sec:discussion}
collects these points.

\section{One ledger for both architectures}\label{sec:ledger}

\paragraph{The compositional network.} How can a compartment remember a bit without a template?
Consider a well-mixed compartment, such as a droplet or protocell, holding $x$ molecules of a species
$X$ and $y$ molecules of a partner species $Y$, with total $n=x+y$. It exchanges fuel $F$ and waste $W$
with a bath. We use the network of the companion paper~\cite{Mislan2026}. A growing compartment has
no fixed volume, so the compartment is held at a fixed osmotic pressure $p$, which for an ideal solution
equals its solute concentration: its volume fluctuates with mean $(n+1)/p$ and mean inverse $p/n$, and
it swells as it fills. Averaging mass-action rates over this volume gives the rates below:
unimolecular steps scale with a count, bimolecular steps with a product of counts times $p/n$, and
pair input from the bath with the volume, $(n+1)/p$. With pairing strength $h$ and interconversion
rate $\ell\ge0$, the reversible reactions of one slot are
\begin{center}\small
\begin{tabular}{lll}\toprule
reaction & forward rate & reverse rate\\\midrule
$F+X\rightleftharpoons2X$ (autocatalytic birth) & $b\,x$ & $p\,x(x-1)/n$\\
$X+Y\rightleftharpoons2W$ (annihilation) & $hp\,xy/n$ & $h(n+1)/p$\\
$X\rightleftharpoons Y$ (interconversion) & $\ell\,x$ & $\ell\,y$\\\bottomrule
\end{tabular}
\end{center}
together with the same birth reaction for $Y$. All rates are in units of the bath turnover. The bit
is the sign of $x-y$. Annihilation removes one molecule of each kind, which sharpens the contrast
$r=(x-y)/n$; interconversion and pair input from waste blur it. The reference weights for one slot are
$\Pi(x,y)=n!\,p^{-n}/(x!\,y!)$, symmetric in $X$ and $Y$. At $b=1$, detailed balance on every
allowed edge and a finite normalizer give an equilibrium probability law. A stronger drive makes the compartment grow while it keeps a steady
contrast: its counts grow at rate $\lambda=b-2\ell-p$ while concentration and contrast stay fixed.
We call this growing state the \emph{polarized ray} (Section~\ref{sec:composition}). A $k$-bit word
uses $k$ independent pairs $(X_i,Y_i)$. When the compartment reaches a threshold count it divides,
and each molecule joins one of the two daughters by a fair coin~\cite{Mislan2026}. At the benchmark
($h=3$, $\ell=1/8$, $p=4$, $b=5$) the compartment grows at rate $\lambda=3/4$ with contrast $r=3/4$.

\paragraph{The template copolymer.} A strand grows at its tip. A monomer of type $\sigma$ (correct $c$
or wrong $w$) joins at rate $bk_\sigma$ and the terminal monomer leaves at rate $\nu_\sigma$. The
elementary specificities are the energetic ratio $s_{\rm en}=K_c/K_w$ with $K_\sigma=k_\sigma/\nu_\sigma$,
and the kinetic ratio $s_{\rm kin}=k_c/k_w$. Their maximum is the elementary specificity $s_0$;
when discrimination comes from a binding free-energy difference, $s_0=e^{\Delta\Delta G/k_BT}$. Proofreading stages discard bound
monomers to waste (Section~\ref{sec:proofreading}). Strands break by hydrolysis at rate $\lseq$ per
bond and are re-ligated reversibly.

\paragraph{One bath.} In both architectures the fuel is the activated monomer $F$ and the waste is
its spent form $W$, held at activity ratio $b$. Free energy is therefore measured in one currency,
$\Delta\mu=k_BT\ln b$ per fuel molecule. At the benchmark $b=5$ this is $3.99$\,kJ/mol at 298\,K.

\begin{theorem}[Unified ledger]\label{thm:ledger}
Consider a finite path of reversible jumps and positive reference weights $\Pi$. Write
$\Sigma_{\rm med}$ for the sum of the forward/reverse log-rate ratios along the path,
$J_F$ for the net number of fuel molecules consumed, $\Delta B$ for the net increase of
built material and $J_W$ the net waste released. Then:
\begin{enumerate}[label=(\roman*)]
\item let $R=\Pi(x')/\Pi(x)$ on an allowed edge. The forward/reverse rate ratios are $bR$ for
birth and template incorporation, and $R$ for pair input, interconversion and hydrolysis, each
paired with its reverse reaction;
\item if every step obeys $w(x\to x')/w(x'\to x)=b^{\Delta F}R$, where $\Delta F$ is its net fuel use,
every closed cycle has forward/backward rate ratio $b^{\text{net fuel}}$, so at
$b=1$ every cycle is balanced;
\item under the same stepwise balance law, $\Sigma_{\rm med}=(\ln b)\,J_F+\ln\Pi(x_\tau)-\ln\Pi(x_0)$;
\item for each list of encoded events, $J_F=\Delta B+J_W$. A proofreading discard consumes one net
fuel and releases one waste with no change in built material. For composition, $J_W=2J_{\rm ann}$, twice the number of
net annihilations.
\end{enumerate}
\end{theorem}
\noindent The proof is in Appendix~A; Appendix~G lists the Lean
declarations.

\begin{numerics}
We checked parts (i)--(iv) using exact rational evaluations on 273{,}444 edges of finite chains, with
zero error. Along stochastic trajectories the pathwise identity holds to $4\times10^{-14}$.
\end{numerics}

\begin{proposition}[Ensemble ledger]\label{prop:ensemble}
Let the trajectories up to a stopping time $\tau$ form a finite set $\Gamma$ with probabilities
$Q(\gamma)>0$, and let $P_0$ and $P_\tau$ be the laws of the initial and final states. Let
$\Pi>0$ be weights for which every path satisfies the pathwise ledger of
Theorem~\ref{thm:ledger}(iii), with fuel work $W_F=(\ln b)J_F$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\E W_F=\E\Sigma+D(P_\tau\|\Pi)-D(P_0\|\Pi)$, where $\Sigma$ is the total entropy production,
the medium part plus $\ln P_0(x_0)-\ln P_\tau(x_\tau)$, and $D(P\|\Pi)=\sum P\ln(P/\Pi)$;
\item if $P$ is a probability law with positive mass on a finite non-empty set $A$, $\Pi>0$ on $A$
and $\sum_A\Pi\le Z$, then $D(P\|\Pi)\ge-\ln Z$;
\item the weights of one compositional slot on the level $x+y=n$ sum to $(2/p)^n$.
\end{enumerate}
\end{proposition}

\begin{remark}
For one slot with $p>0$, the normalizer $Z_\Pi=\sum_n(2/p)^n$ is finite exactly when $p>2$.
Part~(ii) then provides a lower bound on relative entropy. Bounding the endpoint correction
uniformly over time requires control of the endpoint laws.
\end{remark}

\noindent We compare the architectures using fuel work per bit per division. On a finite path law,
expected fuel work and expected total entropy production agree when the endpoint relative
entropies agree. Otherwise their difference is exactly the change in relative entropy.

\scope The ensemble identity is proved for finite path laws. Its extension to unbounded division
times requires integrability of the work and endpoint terms (Appendix~A).

\section{Composition: slow growth is expensive}\label{sec:composition}

\paragraph{The polarized ray.} In the large-copy-number limit, the concentrations of $X$ and $Y$ in a
compartment that grows at rate $\lambda$ obey polynomial fluid equations
(Appendix~B). Their polarized stationary solution, the \emph{polarized ray}, is
described by the following quantities. Let $h>1$, $\ell\ge0$ and $p>0$, and put
\[J=\frac{h-1}{2},\qquad a=Jp-2\ell-\frac{2h}{p},\qquad \eta=\frac{2h(\ell+1/p)}{h-1}.\]
The ray has total concentration $p$ and signed concentration $s$ with $s^2=pa/J$, so it exists when
$a>0$ and its contrast is $r=s/p=\sqrt{a/(Jp)}$. At fuel activity $b=\lambda+2\ell+p$ its fuel current
is $j_F=bp-(p^2+s^2)/2$ and its annihilation current is $j_{\rm ann}=h(\ell p+1)/(h-1)$. The fuel per
inherited molecule is $\varphi=j_F/(\lambda p)$, and the work per inherited molecule is
$w(\lambda,p)=\varphi\ln b$.

\begin{theorem}[Compositional fuel and floor]\label{thm:comp}
On the polarized ray, with $h>1$, $p>0$ and $\ell\ge0$:
\begin{enumerate}[label=(\roman*)]
\item $j_F=p(\lambda+\eta)$, and $j_F-2j_{\rm ann}=\lambda p$: the fuel not spent on annihilation is
the growth current;
\item for $\lambda>0$, the fuel per inherited molecule is
$\varphi=1+\eta/\lambda=1+2h(\ell+1/p)/((h-1)\lambda)$, with $\eta>0$; it diverges in slow growth:
$\varphi>B$ whenever $0<\lambda<\eta/B$;
\item heredity needs a drive above a floor: a positive contrast ($a>0$) forces
$p^2>4h/(h-1)>4$, and on a growing ray ($\lambda>0$) the drive is $b=\lambda+2\ell+p>2$;
\item if $a>0$, the work $w(\lambda,p)$ has exactly one minimizer $\lambda^*>0$ at fixed $p$; and at
$\ell=0$, $w(\lambda,p)=w(p,\lambda)$.
\end{enumerate}
\end{theorem}

\begin{remark}
The fluid equations, their polarized solution and the convergence of the stochastic fuel per
inherited molecule to $\varphi$ as the copy number grows (Kurtz's law of large
numbers~\cite{Kurtz1971}) are conventional and are not formalized. Theorem~\ref{thm:comp} is proved
for the quantities defined above.
\end{remark}

\noindent Slow growth is expensive for a reason that runs against thermodynamic intuition, where
slowing a process down usually lowers its dissipation. A compositional bit is held up by turnover.
Interconversion and pair input from waste keep mixing the two forms, and annihilation keeps removing
the mixed pairs, so the
compartment burns fuel at the housekeeping rate $\eta$ per resident molecule whether it grows or not.
The slower it grows, the more of this fuel is charged to each molecule it passes on. Growing faster
needs a stronger drive $b=\lambda+2\ell+p$, and each fuel molecule then costs more, $\ln b$; the two
effects balance at the unique optimal growth rate of part~(iv).

\begin{numerics}
At the benchmark ($h=3$, $\ell=1/8$, $p=4$, $\lambda=3/4$, so $b=5$), $\eta=9/8$ and $\varphi=5/2$
exactly (Lean: \lean{benchmark\_eta\_phi}). The work per inherited molecule is $w=4.0236\,k_BT$
($9.97$\,kJ/mol). Figure~\ref{fig:composition}(a) shows the divergence at slow growth, together with
stochastic simulations: at $\lambda=3/4$ the measured fuel per molecule is $2.43$ against $2.5$, and
at $\lambda=0.3$ it is $4.79$--$5.08$ against $4.75$.
\end{numerics}

\begin{numerics}[A floor needs a contrast constraint]
Minimizing $w$ over all parameters sends the optimum to zero contrast. The compartment then saves
fuel by erasing the bit it was meant to keep. The meaningful floor is therefore the least work
\emph{at a required contrast} $\rho$ (Table~\ref{tab:floor}, Figure~\ref{fig:composition}b). Found
numerically, the constraint binds in 51 of 60 cases, and the floor lies between $2.2$ and $4.4\,k_BT$
per inherited molecule.
\end{numerics}

\begin{table}[h]\centering\small
\begin{tabular}{lcccc}\toprule
cooperativity $h$, interconversion $\ell$ & $\rho=0.25$ & $0.5$ & $0.75$ & $0.9$\\\midrule
$1.5,\ 1/8$ & 3.195 & 3.198 & 3.248 & 3.437\\
$3,\ 1/8$ & 2.655 & 2.659 & 2.703 & 2.857\\
$10,\ 1/8$ & 2.421 & 2.427 & 2.472 & 2.614\\
$3,\ 1/2$ & 3.256 & 3.267 & 3.332 & 3.535\\\bottomrule
\end{tabular}
\caption{Least work per inherited molecule ($k_BT$) at required contrast $\rho$, found numerically
(Nelder--Mead from six starts). The optimal fuel per molecule is
$\varphi_{\rm opt}=1.14$--$1.51$.}\label{tab:floor}
\end{table}

\begin{theorem}[Mission budget]\label{thm:mission}
Consider a compositional policy that passes a $k$-bit word, with $M$ molecules per bit, to both
daughters at each of $T$ divisions, failing with probability at most $\delta$. Suppose that, as the
companion paper proves for this network when $0<\delta\le\tfrac12$~\cite[Theorem~2(iii)]{Mislan2026},
\[kT\,2^{-(2M+1/k)}\le-\ln(1-\delta).\]
Then the policy needs
$M\ge M_{\min}=\tfrac12\bigl[\log_2\bigl(kT/(-\ln(1-\delta))\bigr)-1/k\bigr]$ molecules per bit.
\end{theorem}

\begin{remark}
Each division must create $kM$ new molecules per daughter. The fuel work is $(\ln b)J_F$,
with $J_F=\Delta B+J_W$ by Theorem~\ref{thm:ledger}(iv). In the large-$M$ limit this gives a work per bit per division of at least
$(w_{\min}/2)\bigl[\log_2(kT/(-\ln(1-\delta)))-1/k\bigr](1-o(1))$, and the companion construction
attains it up to constant factors. These large-$M$ statements are not formalized. The companion
paper proves the success bound $1-\delta\le\exp(-kT\,2^{-(2M+1/k)})$ for its stochastic model, and its
Lean package derives the hypothesis of Theorem~\ref{thm:mission} from that bound.
\end{remark}

\begin{numerics}
The work per bit per division divided by $\log_2(kT/\delta)$ lies between $1.94$ and $2.17$ for
$k\le512$ and $T\le10^6$, close to $w/2$.
\end{numerics}

\begin{figure}[t]\centering
\includegraphics[width=\linewidth]{figures/fig2_composition.pdf}
\caption{\textbf{Composition: slow is expensive; sequence: slow is free.} (a)~Work per inherited
molecule of the compositional protocell against growth rate (blue line: exact; dots: stochastic
simulation with $M\ge64$). It diverges as $1/\lambda$. The orange squares show the dissipation per
copied unit of a reversible template against copying speed; it vanishes in the slow limit.
(b)~Least work per inherited molecule at a required contrast, for three cooperativities
(Table~\ref{tab:floor}).}\label{fig:composition}
\end{figure}

\scope The floor is a numerical optimum (Nelder--Mead from six starts), not a proved global minimum.
The mission work bound uses the large-$M$ (fluid) limit and a non-negative waste ratio. The exact
finite-$M$ statements are the ledger and the necessity bound on $M$.

\section{Templates: copying is free, errors are not}\label{sec:templates}

\paragraph{The tail law.} Recall that a monomer of type $\sigma$ joins the tip at rate $bk_\sigma$ and
the terminal monomer leaves at rate $\nu_\sigma$. Let removal depend only on the terminal monomer.
Then the frozen sequence is independent and identically distributed, with $p_\sigma=bk_\sigma/(v+\nu_\sigma)$ at velocity
$v$~\cite{Bennett1979}. We use this classical law to define the tail probabilities below; it is not
formalized (Appendix~C).

\begin{theorem}[Template ledger]\label{thm:template}
Let $b,k_\sigma,\nu_\sigma>0$, $K_\sigma=k_\sigma/\nu_\sigma$ and $v\ge0$, and let
$p_\sigma=bk_\sigma/(v+\nu_\sigma)$ be the tail probabilities. Then:
\begin{enumerate}[label=(\roman*)]
\item the odds of the tail are $p_c/p_w=s_{\rm kin}(v+\nu_w)/(v+\nu_c)$; if correct monomers are
removed no faster than wrong ones ($\nu_c\le\nu_w$), these odds lie between $s_{\rm kin}$ (fast
copying) and $s_{\rm en}=s_{\rm kin}\nu_w/\nu_c$ (slow copying) for every $v\ge0$, so a single step
never beats $s_0$;
\item if removal does not depend on the monomer ($\nu_\sigma=\nu$ for all $\sigma$, the zero-order
case), the velocity is $v=\nu(bK-1)$ with $K=\sum_\sigma K_\sigma$, so the strand grows ($v>0$) if and
only if $bK>1$;
\item each incorporated monomer of type $\sigma$ produces entropy
$\ln(bK_\sigma/p_\sigma)=\ln(1+v/\nu_\sigma)$; the entropy per incorporated monomer,
$\sum_\sigma p_\sigma\ln(1+v/\nu_\sigma)$, is non-negative for $v\ge0$ and is zero at $v=0$;
\item suppose copying restarts at site one after the first error. Conditional on reaching each
site in each attempt, the error probability is $0<\varepsilon<1$. The
expected attempt length divided by the success probability is
$\sum_{j<k}(1-\varepsilon)^j/(1-\varepsilon)^k=((1-\varepsilon)^{-k}-1)/\varepsilon\ge(e^{k\varepsilon}-1)/\varepsilon$
incorporations per faithful $k$-mer.
\end{enumerate}
\end{theorem}

\begin{remark}
That $n$ ideal, irreversible kinetic-proofreading stages reach odds $s_0^{\,n+1}$ is the classical
result of Hopfield and Ninio~\cite{Hopfield1974,Ninio1975}; Section~\ref{sec:proofreading} analyses
stages driven at finite affinity. The case $\nu_c>\nu_w$ of part~(i) is symmetric, with the roles of
$s_{\rm kin}$ and $s_{\rm en}$ exchanged.
\end{remark}

\noindent In words, a template can copy at vanishing cost in the slow limit; the dissipation per copied
monomer vanishes at $v=0$ (Figure~\ref{fig:composition}a). Accuracy, however, is capped at $s_0$ per
step, and demanding a faithful \emph{word} without proofreading costs exponentially in its length. At
$k=40$ and $\varepsilon=10/91$ (that is, $s_0=8.1$), abortion needs more than $900$ incorporations per
faithful copy (Corollary~\ref{cor:witness}); the exact value is $948.7$, against $905$ in Monte
Carlo. Proofreading is the way out, and the next question is
what it costs.

\begin{theorem}[Kinetic proofreading tax]\label{thm:tax}
Consider a finite pipeline of discard stages and let $s_0\ge1$. Stage $i$ discards correct monomers
with probability $x_i\in[0,1)$ and wrong ones with probability $y_i<1$, and its discard odds favour
wrong monomers by at most $s_0$: $y_i/(1-y_i)\le s_0x_i/(1-x_i)$. Then the odds gain of stage $i$ is
$G_i=(1-x_i)/(1-y_i)\le1-x_i+s_0x_i$, and
\[\textstyle\sum_i\ln(1-x_i+s_0x_i)\le(s_0-1)\bigl(-\ln\prod_i(1-x_i)\bigr).\]
Hence, for $s_0>1$, if the pipeline raises the odds from $s_0$ to a target $X$ (from here on,
$X$ without an expectation denotes target odds, not the species) and keeps a fraction
$S=\prod_i(1-x_i)$ of correct monomers, then $\ln(1/S)\ge\ln(X/s_0)/(s_0-1)$: at least
$(X/s_0)^{1/(s_0-1)}$ correct monomers are incorporated per \emph{accepted} one.
\end{theorem}

\noindent The tax is the price of discarding correct monomers along with wrong ones. It grows as a
power of the target odds. This is why Hopfield's $s_0^{\,n+1}$ is not free: a pipeline that reaches
odds $X$ discards correct monomers at a rate that grows polynomially in $X$.

\begin{proposition}[Fair-coin assortment]\label{prop:coin}
If a cell carries $m\ge1$ indivisible copies and division splits them by independent fair coins, then
$2^m-2$ of the $2^m$ equally likely splits give each daughter a copy, so both daughters receive at
least one copy with probability $1-2^{1-m}$. Over $T$ independent divisions at risk $\delta<1$, with
$y=2^{1-m}$, success with probability at least $1-\delta$ forces $Ty\le-\ln(1-\delta)$, and
$Ty\le\delta$ suffices.
\end{proposition}

\noindent Without a segregation mechanism, a template genome must therefore be present in
$m\approx\log_2(T/\delta)$ copies, which multiplies its cost. Linked segregation (anything that
gives each daughter one copy, $m=2$) removes this tax. Monte Carlo reproduces the fair-coin
probabilities $0.5$, $0.75$ and $0.9375$ for $m=2,3,5$.

\scope The tail law rests on Bennett's product argument for terminal-dependent removal, which we
checked by simulation in 16 cases but did not formalize. The tax of Theorem~\ref{thm:tax} assumes discard odds discriminate by at most $s_0$, which
holds for kinetic discard pipelines. Section~\ref{sec:proofreading} tests it in thermodynamically
balanced stages. Fair-coin assortment assumes independent carriers.

\section{Proofreading at finite fuel affinity: a kinetic--thermodynamic duality}\label{sec:proofreading}

Kinetic proofreading is usually analysed with irreversible discard steps. The fuel affinity is then
implicitly infinite. When the discard is driven by the same weak bath that drives everything else,
the discard can run backwards: waste can re-attach. That changes the attainable gain. To model
this we resolve the single tip step of Section~\ref{sec:templates} into reversible binding of fuel
(rate $bk_\sigma$, release $u_\sigma$), discard of the bound monomer to waste (rate $d_\sigma$,
re-attachment $d^-_\sigma$), and lock-in of the bound monomer at rate $\omega$.

\paragraph{The balanced stage.} At one template site, consider an empty state $0$ and a bound state
$\sigma^*$ for each monomer type $\sigma$:
\begin{itemize}
\item fuel binds, $0\to\sigma^*$, at rate $bk_\sigma$, and is released at rate $u_\sigma$;
\item the bound monomer is discarded to waste, $\sigma^*\to0$, at rate $d_\sigma$;
\item waste re-attaches, $0\to\sigma^*$, at rate $d^-_\sigma$;
\item lock-in, $\sigma^*\to$ (accepted, next site), happens at rate $\omega$.
\end{itemize}
The cycle ``bind fuel, discard to waste'' must have Wegscheider ratio $b$ (Theorem~\ref{thm:ledger}),
that is $(bk_\sigma)\,d_\sigma=b\,(d^-_\sigma u_\sigma)$. For $u_\sigma\ne0$ this forces
$d^-_\sigma=K_\sigma d_\sigma$ with $K_\sigma=k_\sigma/u_\sigma$ (Lean: \lean{reattach\_forced}).
Solving for the stationary occupancy, relative to the empty site, gives
\[ p_{\sigma^*}=\frac{bk_\sigma+K_\sigma d_\sigma}{u_\sigma+d_\sigma+\omega},\qquad
\text{accepted flux }\omega\,p_{\sigma^*},\qquad \text{net discard }d_\sigma p_{\sigma^*}-K_\sigma d_\sigma. \]
At lock-in rate $\omega=0$ (the quasistatic stage), $p_{\sigma^*}=K_\sigma\,g(t_\sigma)$ with
$t_\sigma=d_\sigma/u_\sigma$ and
\[ g(t)=\frac{b+t}{1+t}, \]
which lies in $[1,b]$ and is non-increasing in $t\ge0$ for $b\ge1$ (Lean: \lean{occupancy\_quasistatic},
\lean{stage\_factor\_bounds}, \lean{stage\_factor\_antitone}). The odds of the stage are therefore
$(K_c/K_w)\cdot g(t_c)/g(t_w)$. The first factor is the energetic discrimination, at most $s_0$. The
second is the \emph{proofreading gain}. If the discard channel discriminates by at most $s$
($t_w\le s\,t_c$), the gain is at most $g(t_c)/g(st_c)$, because $g$ decreases in $t$. The stationary
occupancy formula is a direct calculation (Appendix~D) and is the definition of the
odds in the theorems below.

\begin{theorem}[Sharp stage cap]\label{thm:cap}
For $s\ge1$, $b\ge1$ and every $t\ge0$,
\[ \frac{g(t)}{g(st)}\le\Gs(s,b)=\left(\frac{1+\sqrt s\sqrt b}{\sqrt s+\sqrt b}\right)^{2}, \]
with equality at $t=\sqrt b/\sqrt s$. Hence a balanced stage with $k_\sigma,u_\sigma>0$ and
$d_\sigma\ge0$, whose energetic and discard discriminations are both at most $s_0\ge1$
($K_c\le s_0K_w$ and $t_w\le s_0t_c$), has quasistatic odds at most $s_0\,\Gs(s_0,b)$.
\end{theorem}

\begin{proof}[Idea of proof]
Write $a=\sqrt s$ and $c=\sqrt b$. Clearing denominators, the claim becomes the polynomial
inequality $(1+ac)^2(1+t)(c^2+a^2t)-(a+c)^2(c^2+t)(1+a^2t)\ge0$. Its left side factors exactly as
$(a^2-1)(c^2-1)(at-c)^2$, which is non-negative and vanishes at $t=c/a$. The details are in
Appendix~D; Lean: \lean{sharp\_cap\_gap}, \lean{sharp\_stage\_cap}.
\end{proof}

\begin{corollary}[Properties of the cap]\label{cor:cap}
For $s,b\ge1$:
\begin{enumerate}[label=(\roman*)]
\item $1\le\Gs(s,b)\le\min(s,b)$, with $\Gs=1$ at equilibrium ($b=1$), and $\Gs>1$ when $s,b>1$;
\item $\Gs$ is non-decreasing in $s$, and $\Gs\to s$ as $b\to\infty$, recovering the kinetic limit;
\item $\Gs(s,b)\le b^{\kappa}$ with $\kappa=(\sqrt s-1)/(\sqrt s+1)$.
\end{enumerate}
\end{corollary}

\noindent So a stage can amplify neither beyond its discrimination $s$, nor beyond its fuel ratio
$b$. Property~(iii) is a sharper version of the second statement, since $\kappa<1$. Numerically, at
the benchmark $b=5$, $\Gs(8.1,5)=2.10$ and $\Gs(32.3,5)=3.00$, far below the kinetic values $8.1$ and
$32.3$ (Figure~\ref{fig:template}b).

\begin{theorem}[Finite speed]\label{thm:speed}
At any lock-in rate $\omega\ge0$, the stage odds are a M\"obius function of $\omega$,
$O(\omega)=R\,(D_w+\omega)/(D_c+\omega)$ with $D_\sigma=u_\sigma+d_\sigma$ and $R\ge0$, and so
$O(\omega)\le\max\{O(0),R\}$. Suppose $s_0,b\ge1$, $k_\sigma,u_\sigma>0$, $d_\sigma\ge0$,
$k_c\le s_0k_w$, $K_c\le s_0K_w$ and $t_c\le t_w\le s_0t_c$. Then $O(\omega)\le s_0\,\Gs(s_0,b)$
for every $\omega\ge0$: speed never helps.
\end{theorem}

\begin{remark}
The hypotheses $k_c\le s_0k_w$ and $t_c\le t_w$ are those under which the fast limit $R$ is also
bounded by $s_0\Gs$.
\end{remark}

\begin{numerics}
We tested the cap on $360{,}000$ random balanced stages with $s_0\in\{8.1,32.3\}$ and
$b\in\{2,5,100\}$, sampling all rates over many orders of magnitude. There were no violations. The
largest observed odds were $0.85$--$0.99$ of the cap. A numerical supremum over $t$ reproduces the
closed form to six digits.
\end{numerics}

\paragraph{What the cap does to the tax (numerical).} In the same samples, the kinetic tax of
Theorem~\ref{thm:tax} holds with margin: the largest ratio of $\ln G_i$ to its bound is $0.61$.
A tempting sharper version replaces $s_0$ by $\min(s_0,b)$ in the tax. It is \emph{false}: it fails in
39 of the 360{,}000 samples, all at $b\le5$. We therefore do not use it. The correct finite-$b$
statement comes from the cap itself.

\begin{theorem}[Work floor and the near-equilibrium dichotomy]\label{thm:floor}
Let $s_0,b>1$. Suppose proofreading stages compose multiplicatively, so that $n\ge0$ stages give odds
at most $s_0\,\Gs(s_0,b)^n$, and each stage consumes at least one fuel molecule per accepted monomer.
Then reaching odds $X>s_0$ requires:
\begin{enumerate}[label=(\roman*)]
\item $n\ge\ln(X/s_0)/\ln\Gs(s_0,b)$ stages, and $n\ge\ln(X/s_0)/\ln b$; this lower bound tends to
infinity as $b\downarrow1$;
\item fuel work at least $n\ln b\ \ge\ \ln(X/s_0)/\kappa$ per accepted monomer, with
$\kappa=(\sqrt{s_0}-1)/(\sqrt{s_0}+1)$, \emph{independently of $b$};
\item without proofreading ($X\le s_0$), the work per monomer is $\ln b$, which tends to $0$ as
$b\to1$.
\end{enumerate}
\end{theorem}

\noindent This is the kinetic--thermodynamic duality of the title of this section. Near equilibrium,
copying itself becomes free, but accuracy beyond $s_0$ does not. The number of stages blows up, and
their total work stays above a floor set only by the specificity and the target odds
(Figure~\ref{fig:template}c). The reason is that two small quantities cancel. Write $b=1+\epsilon$.
Each stage then gains little, $\ln\Gs(s_0,1+\epsilon)=\kappa\epsilon+O(\epsilon^2)$, so at least
about $\ln(X/s_0)/(\kappa\epsilon)$ stages are needed; but each stage also costs little, a fuel
molecule worth $\ln b\approx\epsilon$. Their product tends to $\ln(X/s_0)/\kappa$, so near
equilibrium the floor is the leading-order cost of the fewest stages that the cap allows. Numerically, at $s_0=8.1$ the floor is $4.80\,k_BT$ per monomer for
$X=81$, and $14.39\,k_BT$ for $X=8100$. At $b=1.01$ these targets need $483$ and $1{,}447$ stages
respectively.

\begin{table}[t]\centering\small
\begin{tabular}{@{}lcc|cc|c@{}}\toprule
& \multicolumn{2}{c|}{kinetic limit (gain $s_0$)} & \multicolumn{2}{c|}{matched bath $b=5$: lower bound} & $b=5$, achieved\\
$s_0$ & linked & fair coin & linked & fair coin & linked\\\midrule
3    & 4.2--96 & 46--3300 & \textbf{5.9--5800} & \textbf{87--3.2e5} & 3.6e4--3.5e12\\
8.1  & 0.42--0.73 & 3.2--12 & 0.72--0.76 & \textbf{5.0--13.7} & 32--4.5e4\\
32.3 & 0.18--0.22 & 1.3--3.6 & 0.46--0.50 & \textbf{3.1--8.1} & 2.3--54\\
1000 & 0.09--0.12 & 0.69--1.6 & 0.23--0.31 & \textbf{1.7--5.2} & 0.42--2.0\\\bottomrule
\end{tabular}
\caption{\textbf{Growth costs: template over composition}, as the ratio of work per bit per division,
evaluated numerically. Ranges are over $k\in\{8,64,512\}$ and $T\in\{10,10^3,10^6\}$, with $\delta=0.01$. The composition
cost is achievable in the large-copy-number limit, so a template \emph{lower bound} above 1 (bold)
indicates that composition is cheaper. The kinetic-limit columns assume every stage gains the full $s_0$, which needs a fuel far
stronger than the bath. The last column uses canonical stages at the sharp gain $\Gs$.}\label{tab:growth}
\end{table}

\begin{numerics}[Growth costs revisited]
Table~\ref{tab:growth} compares the two architectures during growth. In the kinetic limit, a linked
template is cheaper than composition at $s_0\gtrsim8$, but that limit is not available from the bath
itself. At the matched bath $b=5$ the lower bound, evaluated at the listed parameters, gives a clean
negative result: \emph{fair-coin templates are more expensive than composition at every specificity
examined}, and so are all templates at $s_0=3$. Linked templates at
$s_0\ge8.1$ are undecided: the lower bound is below composition, while the canonical scheme is above
it. In every case the two costs scale the same way with $k$, $T$ and $\delta$. Growth alone does not
force the switch.
\end{numerics}

\begin{figure}[t]\centering
\includegraphics[width=\linewidth]{figures/fig3_template.pdf}
\caption{\textbf{The price of accuracy.} (a)~Monomers per faithful $k$-bit word at $s_0=8.1$. Aborting
at the first error grows exponentially; proofreading to 99\% whole-word fidelity grows slowly. The
dashed line is composition doing the same task. (b)~The sharp per-stage cap $\Gs(s,b)$
(Theorem~\ref{thm:cap}) against the fuel ratio, for three specificities. Dots are numerical suprema;
dotted lines mark $s$; the dashed line is $b$. (c)~Least work per kept monomer near equilibrium.
Without proofreading it vanishes as $b\to1$. Proofreading to odds 81 or 8100 stays above the
$b$-independent floor $\ln(X/s_0)/\kappa$ (dashed), although the number of stages
diverges.}\label{fig:template}
\end{figure}

\scope The cap and the finite-speed bound are theorems for the single-site balanced stage. That
stages compose multiplicatively ($n$ stages give odds at most $s_0\Gs^{n}$) is an \emph{assumption},
natural for sequential discard checkpoints but not proved for arbitrary networks of stages. The
results also do not cover error correction by re-reading or by mechanisms outside discard pipelines.
The canonical scheme in the last column of Table~\ref{tab:growth} is one construction, not an optimum.
For linked templates the gap between lower bound and construction is open.

\section{The horizon: neutral transmission versus selection}\label{sec:horizon}

How accurate must a template be? That depends on what is asked of it. Neutral transmission asks for
a word that survives $T$ divisions \emph{without any change}, because nothing removes mutants. Under
selection, mutant lineages are purged, and only a fraction of copies need be faithful at each
generation. Eigen's error threshold is the classical statement of this second case~\cite{Eigen1971}.

\begin{theorem}[Horizon dichotomy]\label{thm:horizon}
Let $\varepsilon<1$ be the per-monomer error probability and $X=(1-\varepsilon)/\varepsilon$ the odds.
\begin{enumerate}[label=(\roman*)]
\item \emph{Neutral.} If a $k$-bit word must pass $T$ divisions unchanged with probability at least
$1-\delta$, that is $(1-\varepsilon)^{kT}\ge1-\delta$ with $0<\delta<1$, then
$kT\varepsilon\le L:=-\ln(1-\delta)$, so $X\ge kT/L-1$ for $\varepsilon>0$. For $s_0>1$, $b>1$ and
every constant $C$, there is $T_0$ such that for all $T\ge T_0$ every such $X$ gives
$\ln b\,(X/s_0)^{1/(s_0-1)}>C\ln T$.
\item \emph{With selection.} If selection keeps a lineage whenever at least a fraction $q^*$ of its
copies is faithful, then $\varepsilon\le1$ and $k\varepsilon\le1-q^*$ suffice: $(1-\varepsilon)^k\ge q^*$.
The requirement does not involve $T$.
\item \emph{Achievable neutral comparison.} Fix a binary word length $k\ge1$, a risk
$0<\delta<1$, a bath ratio $b>1$ and specificity $s_0>1$. Work is net fuel times $\ln b$,
divided by the $kT$ scheduled bit-divisions, including fuel spent on failed missions.
Start in the prepared return neighbourhood of the growing, polarized branch. Assume its
fixed-time one-division failure bound $Ae^{-cM}$, with fixed $A,c>0$ and $M\ge M_0$;
the fixed word length is absorbed in $A$~\cite[proof of Proposition~B.3]{Mislan2026}.
Then there is a constant $C$ such that for all large $T$ a finite copy number and a finite
budget per division give both daughters the required word at all $T$ inspections with
probability at least $1-\delta$, following one prescribed daughter. The work is at most
$C\ln T$ on every trace. At the same risk this budget is strictly below the expected work of
any neutral independent-site binary template satisfying the discard tax of
Theorem~\ref{thm:tax} and paying one net fuel per attempt. Specifically, if $S>0$ is
correct-unit survival, $u$ is the mean number of paid attempts per scheduled bit-division,
and $0<\varepsilon<1$, the template inputs are
\[
 (1-\varepsilon)^{kT}\ge1-\delta,\qquad
 \ln(X/s_0)\le(s_0-1)(-\ln S),\qquad S u\ge1-\delta .
\]
Its price is $u\ln b$.
\end{enumerate}
\end{theorem}

\begin{remark}
In part~(iii), the finite budget comes from counting potential reactions, each of which consumes
at most one fuel. It applies even to trajectories that time out. The coefficient $C$ depends on
the return estimate and can be very large. The costs in Figure~\ref{fig:horizon} use a fluid
estimate to illustrate a crossover time. The finite-budget theorem certifies the eventual
ordering and does not specify that time. Part~(ii) concerns the fidelity of one copy under a
supplied selection threshold; it gives no mission-cost comparison under selection.
\end{remark}

\begin{table}[h]\centering\small
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
divisions $T$ & $10^2$ & $10^6$ & $10^9$ & $10^{12}$ & $10^{18}$ & $10^{30}$ & $10^{60}$\\\midrule
composition (fluid estimate) & 40.2 & 68.4 & 88.5 & 108.6 & 148.9 & 229.3 & 426.5\\
template, neutral (lower bound) & 27.4 & 46.7 & 76.2 & 201.7 & 1412 & 6.9e4 & 1.2e9\\
template, selection (lower bound) & 8.05 & 8.05 & 8.05 & 8.05 & 8.05 & 8.05 & 8.05\\\bottomrule
\end{tabular}
\caption{Work per bit per division ($k_BT$) for a $k=64$ word at $s_0=8.1$, $b=5$, $\delta=0.01$
and survivor fraction $1/2$. The neutral template overtakes composition at $T\approx4\times10^9$
($6\times10^8$ for $k=512$). A canonical selection-maintained template ($X=128$, four stages)
costs $34.5\,k_BT$ and beats composition beyond $T\approx34$ divisions. At $k=512$ it costs
$124.5\,k_BT$ and wins only beyond $T\approx10^{14}$.}\label{tab:horizon}
\end{table}

Figure~\ref{fig:horizon} and Table~\ref{tab:horizon} show the dichotomy. It reflects a difference
in dynamics. A compositional slot corrects itself: its chemistry pulls small fluctuations back to the
polarized state in every cycle, so surviving more divisions needs only logarithmically more molecules.
A template has no such restoring force. Once an error is copied, later rounds copy the mutant as
faithfully as the original, so without selection the error rate must fall like $1/(kT)$. The template's
lower bound is the larger of two costs: the number of stages, which grows like $\ln(kT)$, and the
kinetic tax of Theorem~\ref{thm:tax}, which grows like $(kT)^{1/(s_0-1)}$. The first dominates at
moderate $T$; the second takes over near $T\approx10^{9}$, where the neutral curve of
Figure~\ref{fig:horizon} bends upward. For neutral transmission the template's lower bound overtakes
composition after about $4\times10^9$ divisions, a long but finite horizon. Under selection, the lower bound is flat in $T$. A concrete linked template that
uses canonical stages of the sharp gain $\Gs$ already beats composition after a few dozen divisions
for a 64-bit word. Selection supplies the restoring force that sequence chemistry lacks: by removing
mutant lineages, it fixes the required odds independently of $T$. Sequence heredity pays off when
there is selection to clean up its errors.
Composition is the better archive for a long, \emph{unselected} message.

\begin{figure}[t]\centering
\includegraphics[width=\linewidth]{figures/fig4_horizon.pdf}
\caption{\textbf{The horizon dichotomy} (Theorem~\ref{thm:horizon}). Work per bit per division
against the number of divisions the word must survive, for word lengths 64 and 512 ($s_0=8.1$,
$b=5$). Composition (blue) grows logarithmically. The neutral template's lower bound (orange) grows
as a power of $T$ and eventually exceeds it. With selection (green) the template's lower bound is
flat. The dashed green line is an achievable selection-maintained template.}\label{fig:horizon}
\end{figure}

\scope Part~(i) uses the kinetic tax, and therefore its discard-odds assumption. Part~(ii) compares a
selected template with a \emph{neutral} compositional mission. We have not analysed whether selection
also removes composition's logarithmic growth in $T$. If it does, the advantage under selection
becomes a constant factor. The survivor fraction $q^*=1/2$ corresponds to a twofold selective
advantage.

\section{Holding a bit: the universal floor and the famine crossover}\label{sec:famine}

During growth, both architectures pay per copy made. During idle time they behave completely
differently.

\begin{theorem}[Universal holding floor]\label{thm:hk}
Consider any reversible chemistry, of any network, that stores a bit as an excess of a species $X$
over a species $Y$, where $X$ and $Y$ interconvert at rate $\ell>0$ per molecule and have equal
standard free energy. Let the state law $P>0$ live on a finite set $A$, and let the interconversion
$X\to Y$ map the states with $X\ge1$ one-to-one onto the states with $Y\ge1$.
Assume both aggregate interconversion fluxes are positive. Then the entropy
production rate of the interconversion edges, with forward flux $\ell X_iP_i$ and reverse flux
$\ell Y_{i'}P_{i'}$, satisfies
\[ \dot\Sigma_\ell\ \ge\ \ell\,(\E X-\E Y)\,\ln\frac{\E X}{\E Y}\ =\ \ell\,n\,r\ln\frac{1+r}{1-r}
=2\ell\,n\,r\artanh r, \]
where $n=\E X+\E Y>0$ and $-1<r=(\E X-\E Y)/n<1$. Every other reversible edge adds a non-negative term,
so the total entropy production rate satisfies $\dot\Sigma\ge\dot\Sigma_\ell$. Moreover:
\begin{enumerate}[label=(\roman*)]
\item over a holding time $\tau$, write $W=\E W_F$ for the expected fuel work, $S=\E\Sigma$ for the
expected entropy production, and $D_0=D(P_0\|\Pi)$, $D_1=D(P_\tau\|\Pi)$ for the boundary terms, so that
$W=S+D_1-D_0$ by Proposition~\ref{prop:ensemble}. If $S\ge R\tau$ and $D_1\ge-c$, then
$W\ge R\tau-D_0-c$; holding $k$ bits of $M$ molecules each at contrast $r$ gives
$R=2kM\ell r\artanh r$;
\item with no fuel ($W=0$) and $R>0$, the memory survives at most $\tau\le(D_0+c)/R$;
\item for the pump $Y+F\rightleftharpoons X+W$ at rate $\chi>0$, take the stationary
ratio $X/Y=(\ell+\chi b)/(\ell+\chi)$. Its signed gap $b-X/Y=\ell(b-1)/(\ell+\chi)$ tends to $0$ as
$\chi\to\infty$.
\end{enumerate}
\end{theorem}

\noindent The proof is two applications of the log-sum inequality to the interconversion edge
(Appendix~E). It needs nothing else about the network, which is why the bound is
universal under the stated hypotheses. Part~(iii) checks convergence of the concentration ratio.
Sharpness of the dissipation floor also uses the pump flux: at stationarity the net pump flux
balances the interconversion flux, while the pump affinity $\ln(bY/X)$ tends to zero.

\begin{numerics}
Figure~\ref{fig:housekeeping}(a) shows the pump approaching the floor: floor/actual $=0.16$, $0.63$,
$0.94$, $0.994$, $0.9994$ and $1.0000$ as $\chi$ grows over six decades. The protocell of the
companion analysis~\cite{Mislan2026}, held at zero growth, pays $8.2$--$10.1$ times the floor
(Figure~\ref{fig:housekeeping}b). A covalent template has no such floor; it pays only when a bond
breaks.
\end{numerics}

\begin{figure}[t]\centering
\includegraphics[width=\linewidth]{figures/fig5_housekeeping.pdf}
\caption{\textbf{Holding a compositional bit costs a steady flux} (Theorem~\ref{thm:hk}).
(a)~A minimal pump approaches the universal floor as its rate grows. (b)~The protocell of the
companion analysis held at zero growth, against the floor $2\ell r\artanh r$ for two interconversion rates and two sizes
(stochastic simulation). Labels give the ratio.}\label{fig:housekeeping}
\end{figure}

\paragraph{Cost lines.} Per bit and per cycle of growth followed by an idle time $\tau$, both costs
are linear in $\tau$. Composition costs $A_c+B_c\tau$, with $A_c=Mw$ and
$B_c\in[2M\ell r\artanh r,\ M\eta\ln(2\ell+p)]$, between the universal floor and what the protocell
actually pays. A template that re-synthesizes broken strands costs $A_t+B_t\tau$, with
$A_t=(m/2)f\ln b$ and $B_t=mk\lseq f\ln b$, where $f$ is fuel per accepted monomer (lower bound
$f_{\rm lb}$ from Theorem~\ref{thm:floor} and the tax; achievable $f$ from the canonical scheme) and
$m$ the copy number.

\begin{proposition}[Regimes]\label{prop:regimes}
\begin{enumerate}[label=(\roman*)]
\item \emph{Forced takeover.} If $B_t<B_c$, the template is cheaper than even the compositional
\emph{floor} for all $\tau>\tau^*=(A_t-A_c)/(B_c-B_t)$.
\item \emph{Reversal.} If the template's lower-bound slope exceeds the slope of achievable
composition, $B_c<B_t$, then composition is cheaper for all $\tau>(A_c-A_t)/(B_t-B_c)$. With
$B_t=mk\lseq f_{\rm lb}\ln b$, $B_c=M\eta\ln(2\ell+p)$ and $m\lseq f_{\rm lb}\ln b>0$, this happens
exactly for word lengths $k>k_{\rm rev}=M\eta\ln(2\ell+p)/(m\lseq f_{\rm lb}\ln b)$.
\end{enumerate}
\end{proposition}

\begin{remark}
For stable strands ($\lseq\to0$), $B_t\to0$, so the takeover of part~(i) is eventually forced. Since
$\eta$ grows with $\ell$, the ceiling $k_{\rm rev}$ is roughly proportional to $\ell/\lseq$.
\end{remark}

\begin{numerics}[Regime map]
At the matched bath ($b=5$, $s_0=32.3$; Figure~\ref{fig:famine}) the map has three clear regions:
\begin{itemize}
\item \emph{Stable strands} ($\lseq=10^{-6}$): a linked template is forced after $\tau^*=96$, $158$
and $385$ idle units for $k=8$, $64$ and $512$.
\item \emph{Fragile strands} ($\lseq=10^{-3}$): composition is cheaper again beyond
$k_{\rm rev}\approx400$ bits ($\approx270$ at $s_0=8.1$).
\item \emph{Fair-coin templates} are more expensive than composition at short idle times.
\end{itemize}
In the kinetic limit (stage gain $s_0$), a fair-coin template on a stable strand takes over after
$\tau^*\approx25$--$160$. The reversal length shrinks to $k_{\rm rev}\approx32$--$120$ bits. These
values are computed from the bounds at the stated parameters.
\end{numerics}

\begin{corollary}[Exact witnesses]\label{cor:witness}
\begin{enumerate}[label=(\alph*)]
\item Under the restart rule of Theorem~\ref{thm:template}(iv), $k=40$ and $\varepsilon=10/91$
give an expected cost above $900$ incorporations per faithful copy.
\item At $k=48$, let the error probability conditional on reaching each site be $\varepsilon=10/91$.
The template restarts at site one after an error. Each incorporation costs one fuel molecule,
including the erroneous incorporation and all earlier ones in an aborted attempt. The expected
fuel per faithful word, divided by 48, exceeds 50 per bit. The supplied compositional cost
benchmark is $M\varphi=12\cdot(5/2)=30$ fuel molecules per bit. This benchmark carries no
guarantee for the reliability of the compositional word.
\item $m=17$ fair-coin carriers fail at $T=1000$, $\delta=0.01$: their survival probability is
$(1-2^{-16})^{1000}<0.99$.
\end{enumerate}
\end{corollary}

\begin{numerics}
At $s_0=8.1$, the numerical cost comparison places the unproofread template above the
compositional benchmark beyond $k=42$.
\end{numerics}

\begin{figure}[t]\centering
\includegraphics[width=\linewidth]{figures/fig6_famine.pdf}
\caption{\textbf{Idle time forces the switch; fragility reverses it} ($b=5$, $s_0=32.3$, consistent
proofreading costs). (a)~Work per bit per cycle against idle time for a 64-bit word. The blue band is
composition between the universal floor and the protocell's actual burn; the template lines are
achievable costs. (b,c)~Regime maps for linked templates on stable ($\lseq=10^{-6}$) and fragile
($\lseq=10^{-3}$) strands. Orange: achievable template below the compositional floor. Blue: template
lower bound above achievable composition. Gray: undecided.}\label{fig:famine}
\end{figure}

\scope The floor needs two forms with equal standard free energy that interconvert at a symmetric
rate $\ell$. An irreversible deactivation has a stoichiometric floor instead
(Proposition~\ref{prop:stoich}). The regime map brackets composition between the floor and one
concrete protocell, and it uses the canonical template scheme for achievability. The gray zones are
genuinely undecided by our bounds. Starvation simulations confirm that compositional memory is lost
without fuel, but its lifetime does not follow a simple $\ln M$ law (Appendix~F), and we
use only the qualitative fact.

\section{From bits to nucleotides: laboratory translation}\label{sec:lab}

\paragraph{Dictionary.} Real templates use four letters. One nucleotide carries 2 bits, so a $k$-bit
word is $k/2$ nucleotides. A site has three mismatch competitors. If copying gives an overall error
$\varepsilon$ per nucleotide, the \emph{aggregate} odds are $s=(1-\varepsilon)/\varepsilon$. If the
three competitors are equally likely, the per-competitor odds are $(1-\varepsilon)/(\varepsilon/3)=3s=s_1$
(Lean: \lean{per\_competitor\_odds}), with discrimination free energy $\Delta\Delta G=RT\ln s_1$. The ratio $X/s$ that controls proofreading is the same in either
convention. The stage cap and the work floor use $s_1$. At 298\,K, $RT=2.479$\,kJ/mol. Our
benchmark bath $b=5$ is $3.99$\,kJ/mol per fuel molecule.

\paragraph{Selection length.} A master sequence of length $L$ with selective advantage $\sigma$ (here
$\sigma$ is a growth-rate ratio, not the monomer label of Sections~\ref{sec:ledger}
to~\ref{sec:proofreading}) and
error $\varepsilon$ per nucleotide survives selection when $\sigma(1-\varepsilon)^L\ge1$, Eigen's
error threshold~\cite{Eigen1971}.

\begin{proposition}[Selection length and odds]\label{prop:eigen}
Let $0<\varepsilon<1$ and $X=(1-\varepsilon)/\varepsilon$.
\begin{enumerate}[label=(\roman*)]
\item For $\sigma>0$, the master survives exactly when $L\le L_{\max}=\ln\sigma/(-\ln(1-\varepsilon))$.
\item For $\sigma>1$, odds $X\ge L/\ln\sigma$ suffice for survival, and survival forces
$X\ge L/\ln\sigma-1$.
\end{enumerate}
\end{proposition}

\noindent So to keep a sequence longer than $L_{\max}$ the odds must rise to about $L/\ln\sigma$. By
Theorem~\ref{thm:floor}, that costs at least $\ln(X/s)/\kappa(s_1)$ units of $k_BT$ per kept nucleotide,
whatever the fuel (Figure~\ref{fig:lab}).

\subsection*{System A: nonenzymatic RNA copying}
Primer extension with 2-aminoimidazole-activated nucleotides (20\,mM, 50\,mM Mg$^{2+}$, pH~8) has an
overall mismatch frequency of about 11\%~\cite{Duzdevich2021}, i.e.\ $s=8.1$, $s_1=24.3$,
$\Delta\Delta G=7.9$\,kJ/mol.
\begin{itemize}
\item \emph{Length kept by selection} ($\sigma=2$): $L_{\max}=5.9$ nucleotides, about 12 bits. Copying
alone cannot maintain a functional ribozyme.
\item \emph{Stalling as an abortion filter.} After 24\,h, 95\% of mismatches are terminal (not
extended further), against 73\% of correct incorporations~\cite{Duzdevich2021}: 5\% of mismatched
termini are extended, against 27\% of matched ones, so extension after a mismatch is $5.4$ times less
likely. This is an abortion filter, priced by Theorem~\ref{thm:template}(iv). It needs no enzyme and no
fuel beyond the activated monomers themselves, but those monomers are the fuel: it raises the fidelity
of completed strands at the cost of the activated monomers spent on aborted ones. Errors also cluster:
49\% of mismatches that are extended are followed by another mismatch.
\item \emph{What a 182-nt replicator would need.} Odds $X\approx262$, a $b$-independent floor of
$5.3\,k_BT$ per nucleotide, and at least four proofreading stages at $b=5$ (two at $b=100$).
\item \emph{Strand and monomer lifetimes.} The activated monomer hydrolyses with half-life
${\approx}43$\,h (pH~8, 100\,mM Mg$^{2+}$)~\cite{Zhang2019}. Backbone cleavage at 50\,mM Mg$^{2+}$
and 23\,$^\circ$C is roughly $2\times10^{-8}$\,s$^{-1}$ per linkage. This is an extrapolation of the
Li--Breaker rate law~\cite{LiBreaker1999,WaymentSteele2021} beyond its fitted range. It gives a
lifetime of about 100 days for a 6-mer. Citrate chelation protects the backbone about 18-fold, which
was measured at 75\,$^\circ$C and is assumed to transfer, while slowing copying only about
2-fold~\cite{Adamala2013}.
\end{itemize}

\subsection*{System B: a polymerase ribozyme}
For the class~I-derived polymerase ribozymes of Tjhung et al.~\cite{Tjhung2020}, sequence analysis
of full-length products gave an average fidelity of 97\% (24-3) and 96\% (38-6) per nucleotide;
over all oligomeric products, irrespective of length, the fidelity of 24-3 is 92\%. We use 97\% and
92\%, which give aggregate odds $s=32.3$ and $11.5$, that is per-competitor odds $s_1=97$ and
$34.5$. The 38-6 polymerase contains 182
nucleotides~\cite{Portillo2021}.
\begin{itemize}
\item \emph{Length kept}: $L_{\max}=22.8$ nucleotides (full-length fidelity) or $8.3$ (all products).
\item \emph{Self-replication needs} a fidelity of $99.62\%$ (odds $262$; $364$ with a union-bound
margin). This is a factor $X/s=8.1$ above current performance, in line with the
requirement of roughly $99.5\%$ discussed for this ribozyme~\cite{Tjhung2020}.
\item \emph{Proofreading budget.} The gap needs at least two stages at $b=5$, where
$\Gs(97,5)=3.63$, and one stage at $b=100$, where $\Gs=25.1$. The $b$-independent floor is
$2.6\,k_BT$ per nucleotide. The kinetic tax is small: $2.2\%$ extra incorporations.
\item \emph{Strand lifetime.} At pH~7.4, 37\,$^\circ$C and 10\,mM Mg$^{2+}$, the per-linkage cleavage
rate is ${\approx}1.3\times10^{-8}$\,s$^{-1}$~\cite{LiBreaker1999,WaymentSteele2021}. A 182-mer then
lasts about 5 days. The high-Mg$^{2+}$ conditions used for ribozyme copying would shorten this.
\end{itemize}
The thermodynamic message is that the missing factor of about 8 in odds is cheap in energy
(a few $k_BT$ per nucleotide), but it requires a discard channel with real discrimination and a fuel
with $b>\Gs$. A strong nucleotide-triphosphate fuel easily meets the second condition.

\subsection*{System C: carbodiimide-fueled droplets}
Carbodiimide (EDC) chemistry converts carboxylates transiently to anhydrides, which hydrolyse back.
Coacervate droplets built on this cycle dissolve when the fuel runs
out~\cite{TenaSolsona2017,Donau2020}. This is the cleanest available example of a compositional
memory: the bit is the excess of the active form.

\begin{proposition}[Stoichiometric holding floor]\label{prop:stoich}
Suppose an active form is made at rate $J_r$ and lost by irreversible decay at rate $k_dC_A$ and by
any other non-negative loss, at steady state, and each reactivation consumes at least one fuel
molecule ($J_r\le J_F$). Then:
\begin{enumerate}[label=(\roman*)]
\item holding the active concentration $C_A$ needs a fuel flux $J_F\ge k_dC_A$;
\item a fuel stock $F_0$ spent at rate at least $k_dC_A>0$ lasts for a time at most $F_0/(k_dC_A)$.
\end{enumerate}
\end{proposition}
\noindent This is the mass ledger $J_F=\Delta B+J_W$ at steady state. For an irreversible decay, the
log-sum floor of Theorem~\ref{thm:hk} is infinite: every decay event must be undone with fuel.

\begin{itemize}
\item \emph{Minimum fuel flux.} With anhydride hydrolysis $k_d=0.018$\,s$^{-1}$ (half-life 39\,s,
pH~5.3, 25\,$^\circ$C)~\cite{Donau2020}, holding 1\,mM of active form needs at least $1.1$\,mM EDC
per minute. Across the range $k_d=3.8\times10^{-4}$--$3.8\times10^{-2}$\,s$^{-1}$ of related
precursors~\cite{TenaSolsona2017}, it needs $0.023$--$2.3$\,mM/min per mM held.
\item \emph{Consistency check.} A 25\,mM batch of EDC can then sustain 1\,mM for at most 23
minutes. The reported droplet lifetime of about 18 minutes~\cite{Donau2020} corresponds to a
time-averaged active level of about $1.3$\,mM if every EDC molecule passes through the anhydride.
This is an inference, not a measurement.
\item \emph{Against a template.} With a compositional rate of order $10^{-2}$\,s$^{-1}$ and an RNA
backbone near $10^{-8}$\,s$^{-1}$ per linkage, the ratio $\lseq/\ell$ is about $10^{-6}$. A linked
template is then forced after idle times of about 20 minutes ($s_0=32.3$) to a few days ($s_0=8.1$).
The reversal length (Proposition~\ref{prop:regimes}) is $10^{5}$--$10^{7}$ nucleotides, far beyond
any prebiotic sequence.
\end{itemize}

\begin{table}[t]\centering\small
\begin{tabular}{@{}lp{3.5cm}p{4.0cm}p{3.6cm}c@{}}\toprule
& Measure & Prediction & Refuted if & System\\\midrule
F1 & fuel per inherited molecule at 3+ dilution rates & $1+\eta/\lambda$; diverges at slow growth & stays bounded as $\lambda\to0$ with contrast kept & C\\
F2 & fuel flux of a held (non-growing) composition & $\ge k_dC_A$; $\ge2\ell r\artanh r$ for symmetric pairs & contrast held below the floor & C\\
F3 & single-step and per-stage fidelity vs monomer activation $b$ & odds $\le s_0$; per-stage gain $\le\min(s_1,b)$ & gain above $\Gs$ in a balanced stage & A, B\\
F4 & dissipation per nucleotide near stall & $\to0$ without proofreading & a finite floor persists as $v\to0$ & A\\
F5 & parallel starvation of a compositional and a covalent memory & composition lost on the flux time scale; template kept for ${\sim}1/(L\lseq)$ & compositional bit survives without fuel & A + C\\
F6 & template copies per vesicle at division & both daughters supplied w.p.\ $1-2^{1-m}$ & single copies reach both daughters without a mechanism & A\\\bottomrule
\end{tabular}
\caption{\textbf{Experimental decision table.} Each row names a measurable quantity, the prediction,
the outcome that would refute it, and the worked system (A: nonenzymatic RNA; B: ribozyme; C:
EDC-fueled droplets) where it is most accessible.}\label{tab:falsifiers}
\end{table}

\begin{figure}[t]\centering
\includegraphics[width=\linewidth]{figures/fig7_lab_window.pdf}
\caption{\textbf{The laboratory window.} (a)~Longest sequence selection can keep, against copying
odds per nucleotide, for selective advantages 2 and 10. Markers are System A (nonenzymatic RNA) and
System B (ribozyme, all products and full-length). The dotted line is the 182-nt polymerase ribozyme.
(b)~Least proofreading work per nucleotide to keep a sequence of a given length ($\sigma=2$), starting
from the three measured fidelities. This floor holds at every fuel strength.}\label{fig:lab}
\end{figure}

\scope Literature values are as reported. Several are flagged: the Li--Breaker rates beyond their
fitted magnesium range, the transfer of citrate protection from 75\,$^\circ$C, and the temperature of the monomer half-life. System C is priced in
fuel molecules, the unit in which carbodiimide protocols meter their fuel; we found no reliable free
energy of EDC hydration with which to convert it to $k_BT$. The
compositional rate $10^{-2}$\,s$^{-1}$ used in the comparison with a template is illustrative. Ice
eutectic conditions, which also protect RNA, were not quantified.

\section{Discussion: why composition gave way to sequence}\label{sec:discussion}

\paragraph{The asymmetry.} A compositional bit is a population excess that interconversion erodes,
so it is a steady state held up by flux. A sequence bit is a bond pattern, a frozen state that costs
nothing to keep. Everything else follows from this. Slowing down makes composition more expensive
per molecule (Theorem~\ref{thm:comp}) and makes copying free (Theorem~\ref{thm:template}). Idle time
costs composition a universal flux (Theorem~\ref{thm:hk}) and costs a template only its breakage
rate.

\paragraph{The three forcing variables.} Word length does not force the switch during growth: both
costs are logarithmic, and Table~\ref{tab:growth} shows only constant factors. The switch is forced
by:
\begin{itemize}
\item \emph{idle time}, which composition must pay for and a template need not;
\item \emph{selection}, which caps the accuracy a template needs (Theorem~\ref{thm:horizon});
\item \emph{segregation}: linking copies to daughters removes the fair-coin tax.
\end{itemize}
It is limited by \emph{fragility}, which sets a genome-length ceiling proportional to $\ell/\lseq$.
For RNA against a typical compositional rate, that ceiling lies far beyond prebiotic lengths. The
binding constraint for early replicators is accuracy, not energy. Accuracy beyond the single-step
specificity has a $b$-independent energy floor, but a modest one: a few $k_BT$ per nucleotide for a
ribozyme-length genome.

\paragraph{A historical reading.} Within these models, compositional heredity is a good solution for
fast-growing, continuously fed systems that carry short messages. A world with feast--famine cycles,
selection, and any mechanism that links copies to daughters favours covalent sequence storage. Once
selection operates, a template needs accuracy only of order its length, so the energy cost per bit
stops growing with the horizon. We make no claim beyond this thermodynamic statement.

\paragraph{Open problems.}
\begin{enumerate}[label=(\arabic*)]
\item Prove that balanced stages compose multiplicatively, or find a network that beats
$s_0\Gs^{\,n}$.
\item Find lower bounds over all template architectures, including error correction by re-reading.
\item Close the gap for linked templates at matched fuel (Table~\ref{tab:growth}).
\item Analyse composition under selection.
\item Measure $\ell$ and $\lseq$ in one prebiotic system, and run falsifiers F1--F6.
\end{enumerate}

\scope Conclusions are about the stated models, at stated parameters, and within the stated
assumptions: discard-type proofreading, multiplicative composition of stages, symmetric
interconversion for the holding floor, independent carriers for assortment, and a neutral
compositional mission. Appendix~G lists the Lean declarations behind every numbered
result and the modelling steps that the formal statements take as given.

\paragraph{Availability.} The statements, proofs, and Comparator configuration are available in the
\href{https://github.com/lixiviant-ai/palomar-the-thermodynamic-cost-of-heredity/tree/253e2d454ac1af69933a22ade678e68b150c2447}{Lean repository at revision \texttt{253e2d4}}.

\paragraph{Use of AI tools.} The proofs, the Lean formalization, the simulation code and the text
were developed with extensive use of large language models, directed and checked by the author.
The formal statements were verified by the Lean kernel, which does not depend on how a proof was
found. The author takes responsibility for the content.

\ifdefined\MainOnly\else
\appendix
\section{Proofs for the ledger}\label{app:ledger}

\paragraph{Proof of Theorem~\ref{thm:ledger}.} (i)~Check each reaction against
$\Pi(x,y)=n!\,p^{-n}/(x!y!)$. For birth $x\to x+1$, which uses one fuel molecule:
\[\frac{\Pi(x+1,y)}{\Pi(x,y)}=\frac{(n+1)}{p\,(x+1)},\qquad
\frac{w(x\to x+1)}{w(x+1\to x)}=\frac{bx}{p\,(x+1)x/(n+1)}=\frac{b\,(n+1)}{p\,(x+1)}.\]
The ratio of the two is $b$, as claimed. Annihilation $(x,y)\to(x-1,y-1)$ releases two waste
molecules and no fuel. Its rate ratio $hpxy/n$ over $h(n-1)/p$ equals $\Pi(x-1,y-1)/\Pi(x,y)$, with
$\Delta F=0$. Interconversion: $\ell x/(\ell(y+1))=\Pi(x-1,y+1)/\Pi(x,y)$. Template incorporation
uses one fuel molecule and has ratio $bK_\sigma$ against the weight $K_\sigma$ of the added monomer.
Hydrolysis and ligation are balanced with $\Delta F=0$ (Lean: \lean{birth\_balance},
\lean{pairIn\_balance}, \lean{mirror\_balance}, \lean{incorporation\_balance},
\lean{hydrolysis\_balance}).
(ii)~Multiplying the assumed stepwise balance equations around a closed cycle cancels the $\Pi$ factors and leaves $b^{\text{net fuel}}$
(\lean{cycle\_ratio\_product}).
(iii)~The medium entropy production of a path is $\sum\ln(w_{\rm fwd}/w_{\rm bwd})$. Under the same balance law each term is
$\Delta F\ln b+\ln\Pi(\text{after})-\ln\Pi(\text{before})$, and the sum telescopes
(\lean{path\_telescope}).
(iv)~Each reaction conserves monomer units. Summing over a path gives $J_F=\Delta B+J_W$
(\lean{path\_mass}). For composition, net waste is produced only by annihilation, two molecules at a
time (\lean{comp\_waste\_is\_pairs}). \qed

\paragraph{Proof of Proposition~\ref{prop:ensemble}.} (i)~Adding
$\ln P_0(x_0)-\ln P_\tau(x_\tau)$ to the medium entropy in Theorem~\ref{thm:ledger}(iii)
gives the total entropy production
$\Sigma=W_F+\ln(P_0/\Pi)(x_0)-\ln(P_\tau/\Pi)(x_\tau)$. Averaging over the finite path law, the
endpoint terms depend only on the initial and final states, so their expectations are sums over the
marginal laws $P_0$ and $P_\tau$, namely $D(P_0\|\Pi)$ and $D(P_\tau\|\Pi)$
(\lean{ensemble\_ledger}).
(ii)~By concavity of the logarithm, $-D(P\|\Pi)=\sum_AP\ln(\Pi/P)\le\ln\sum_A\Pi\le\ln Z$
(\lean{relEnt\_ge\_neg\_log}).
(iii)~By the binomial theorem, $\sum_{x=0}^n n!\,p^{-n}/(x!(n-x)!)=(2/p)^n$
(\lean{level\_weight\_sum}). \qed

\paragraph{Unbounded stopping times (remark).} On paths stopped at an almost surely finite
division time, the jump sum still telescopes whenever the number of jumps is finite. Taking
expectations requires integrability of the fuel work and the log-weight and marginal terms.
An optional-stopping argument for an entropy martingale would also require its own stopping
hypotheses. The formal ensemble statement treats finite path laws.

\section{Proofs for composition}\label{app:comp}

\paragraph{Proof of Theorem~\ref{thm:comp}.} (i)~Substitute $b=\lambda+2\ell+p$ and $s^2=pa/J$ into
$j_F=bp-(p^2+s^2)/2$. With $J=(h-1)/2$ and $a=Jp-2\ell-2h/p$ this is $p(\lambda+\eta)$
(\lean{ray\_jF}). Then $j_F-2j_{\rm ann}=\lambda p$ is the same substitution
(\lean{ray\_growth}).
(ii)~Hence $\varphi=j_F/(\lambda p)=1+\eta/\lambda$ (\lean{fuel\_per\_molecule},
\lean{phi\_explicit}). For $h>1$, $p>0$ and $\ell\ge0$, $\eta>0$ (\lean{eta\_pos}), and
$\varphi>B$ as soon as $\lambda<\eta/B$ (\lean{phi\_diverges}).
(iii)~$a>0$ means $Jp^2>2\ell p+2h\ge2h$, so $p^2>4h/(h-1)$ (\lean{polarization\_floor}), and
$4h/(h-1)>4$ (\lean{four\_lt\_floor}). Then $p>2$, and $b=\lambda+2\ell+p>2$ for $\lambda>0$
(\lean{drive\_floor}).
(iv)~Write $u=\lambda$, $c=2\ell+p$ and $K=\eta$, so $w=(1+K/u)\ln(u+c)$. On the polarized branch
$K<2c$ (\lean{K\_lt\_two\_c}), and $c\ge p>2$ by (iii). A direct differentiation gives
$\partial_uw=K\,q(u)/u^2$ with
\[q(u)=\frac{u(u+K)}{K(u+c)}-\ln(u+c),\qquad q'(u)=\frac{u\,(u+2c-K)}{K(u+c)^2}>0\quad(u>0).\]
So $q$ is strictly increasing on $(0,\infty)$, with $q(u)\to-\ln c<0$ as $u\downarrow0$ and
$q(u)\to\infty$ as $u\to\infty$. By the intermediate value theorem it has exactly one zero $\lambda^*$;
$w$ decreases on $(0,\lambda^*]$ and increases on $[\lambda^*,\infty)$, so $\lambda^*$ is the unique
minimizer (\lean{unique\_optimal\_growth}; the sign of the slope at a critical point is
\lean{slope\_pos\_at\_critical}). At $\ell=0$, $\eta=2h/((h-1)p)$, and the formula for $w$ is
symmetric in $(\lambda,p)$ (\lean{ell\_zero\_symmetry}). \qed

\paragraph{Proof of Theorem~\ref{thm:mission}.} Write $L=-\ln(1-\delta)>0$. The hypothesis
$kT\,2^{-(2M+1/k)}\le L$ is $2^{2M+1/k}\ge kT/L$, that is $2M+1/k\ge\log_2(kT/L)$, which is
$M\ge M_{\min}$ (\lean{mission\_copy\_necessity}). \qed

\paragraph{The large-$M$ work bound (remark).} Each division must create $kM$ new molecules per
daughter. Net fuel counts new material plus net waste, and each net fuel molecule contributes
$\ln b$ to the work. Kurtz's law of large numbers~\cite{Kurtz1971}
gives $J_F/(kM)\to\varphi$ per cycle in the large-$M$ limit, because the rates are density dependent.
This yields the fluid statement of the remark after Theorem~\ref{thm:mission}; it is not formalized.

\paragraph{Boundary effects.} Two effects do not change any conclusion. First, critical slowing down
near $\lambda=0.1$ makes per-cycle fluctuations large (standard deviation over mean $\approx0.7$), so
simulations need $M\gg v_{\rm cyc}/\lambda$, with $v_{\rm cyc}$ the per-cycle variance. Second, a low-entropy founder receives a one-cycle subsidy
($\varphi\approx1.46$ in its first cycle) of order $kM$, independent of $T$. The finite-$M$ deficit of a
founder started on the ray vanishes as $M$ grows ($2.08\to2.35$ from $M=64$ to $256$).

\section{Proofs for templates}\label{app:template}

\paragraph{The tail law (background).} In the frozen strand, the net incorporation flux of type
$\sigma$ is $J_\sigma=bk_\sigma-\nu_\sigma p_\sigma$, and the composition is $p_\sigma=J_\sigma/v$.
Solving gives $p_\sigma=bk_\sigma/(v+\nu_\sigma)$. This uses Bennett's product argument: with
terminal-dependent removal, the frozen tail is a product measure. Theorem~\ref{thm:template} takes
these $p_\sigma$ as its definition; the product argument itself is not formalized.

\paragraph{Proof of Theorem~\ref{thm:template}.} (i)~The odds are
$(k_c/k_w)\cdot(v+\nu_w)/(v+\nu_c)$, a M\"obius function of $v$ that runs from $s_{\rm en}$ at $v=0$
to $s_{\rm kin}$ as $v\to\infty$; for $\nu_c\le\nu_w$ it stays between the two
(\lean{tailOdds\_between}).
(ii)~Summing $p_\sigma=bk_\sigma/(v+\nu)$ over $\sigma$ gives $v+\nu=b\sum_\sigma k_\sigma=b\nu K$, so
$v=\nu(bK-1)$; with $\nu>0$ this is positive exactly when $bK>1$ (\lean{zero\_order\_velocity\_pos}).
(iii)~$bK_\sigma/p_\sigma=(v+\nu_\sigma)/\nu_\sigma=1+v/\nu_\sigma$ (\lean{tail\_log\_ratio}). Each
term $p_\sigma\ln(1+v/\nu_\sigma)$ is non-negative for $v\ge0$ (\lean{ep\_per\_unit\_nonneg}) and
zero at $v=0$ (\lean{ep\_per\_unit\_zero}).
(iv)~Multiplying the conditional probabilities of a correct incorporation shows that a fresh
attempt reaches site $j+1$ with probability $(1-\varepsilon)^j$. Counting the erroneous
incorporation when an attempt fails, its expected length is
$\sum_{j<k}(1-\varepsilon)^j=(1-(1-\varepsilon)^k)/\varepsilon$ and succeeds with probability
$(1-\varepsilon)^k$. After failure the expected remaining cost is again that of a fresh
attempt. Thus the expected total count equals the expected attempt length divided by its
success probability, giving $((1-\varepsilon)^{-k}-1)/\varepsilon$
(\lean{abortion\_cost\_identity}). The inequality $1-\varepsilon\le e^{-\varepsilon}$ gives
$(1-\varepsilon)^{-k}\ge e^{k\varepsilon}$ (\lean{abortion\_cost\_lower}). \qed

\paragraph{Proof of Theorem~\ref{thm:tax}.} At stage $i$ the odds gain is $G_i=(1-x_i)/(1-y_i)$. The
discrimination hypothesis $y_i/(1-y_i)\le s_0\,x_i/(1-x_i)$ gives
$1-y_i\ge(1-x_i)/(1-x_i+s_0x_i)$, hence $G_i\le1-x_i+s_0x_i$ (\lean{discard\_gain\_le};
\lean{discard\_stage\_gain} is the case of equality in the odds). Then
$\ln(1-x_i+s_0x_i)=\ln(1+(s_0-1)x_i)\le(s_0-1)x_i\le(s_0-1)(-\ln(1-x_i))$. Summing over stages proves
the displayed inequality (\lean{proofreading\_tax}). If the pipeline raises the odds from $s_0$ to
$X$, then $X/s_0=\prod_iG_i$, so $\ln(X/s_0)\le(s_0-1)\ln(1/S)$; for $s_0>1$ this is
$\ln(1/S)\ge\ln(X/s_0)/(s_0-1)$ (\lean{proofreading\_cost\_floor}, and the whole chain in one
statement, \lean{pipeline\_cost\_floor}). \qed

\paragraph{Proof of Proposition~\ref{prop:coin}.} Of the $2^m$ splits, $2^m-2$ give each daughter at
least one copy (\lean{nontrivial\_split\_card}), so the success probability is $1-2^{1-m}$
(\lean{fair\_coin\_success}). Survival over $T$ independent divisions is $(1-y)^T$. Necessity:
$(1-y)^T\ge1-\delta$ with $\ln(1-y)\le-y$ gives $Ty\le-\ln(1-\delta)$
(\lean{assortment\_necessity}). Sufficiency: Bernoulli's inequality gives
$(1-y)^T\ge1-Ty\ge1-\delta$ (\lean{assortment\_sufficiency}). \qed

\section{Proofs for the proofreading duality and the horizon}\label{app:duality}

\paragraph{The balanced stage.} Stationarity of $\sigma^*$ reads
$(bk_\sigma+d^-_\sigma)\,p_0=(u_\sigma+d_\sigma+\omega)\,p_{\sigma^*}$. With $p_0=1$ and $d^-_\sigma=K_\sigma d_\sigma$
this gives the formula in Section~\ref{sec:proofreading}. The cycle condition: the cycle $0\to\sigma^*$
(by fuel) and $\sigma^*\to0$ (by discard) has ratio $(bk_\sigma/d^-_\sigma)(d_\sigma/u_\sigma)$. Setting it
equal to $b$ forces $d^-_\sigma=K_\sigma d_\sigma$. Fuel uptake $bk_\sigma-u_\sigma p_{\sigma^*}$ equals the
accepted plus net discarded flux (mass check, satisfied to $10^{-9}$ in every sample). At $\omega=0$,
$p_{\sigma^*}=(bk_\sigma+K_\sigma d_\sigma)/(u_\sigma+d_\sigma)=K_\sigma(b+t_\sigma)/(1+t_\sigma)$
(Lean: \lean{reattach\_forced}, \lean{occupancy\_quasistatic}).

\paragraph{Lemma D.1 (stage factor).} For $b\ge1$ and $t\ge0$, $1\le g(t)\le b$, and $g$ is
non-increasing. \emph{Proof.} $g(t)-1=(b-1)/(1+t)\ge0$, and $b-g(t)=t(b-1)/(1+t)\ge0$
(\lean{stage\_factor\_bounds}). For $t\le t'$,
$g(t)-g(t')=(b-1)(t'-t)/((1+t)(1+t'))\ge0$ (\lean{stage\_factor\_antitone}). \qed

\paragraph{Proof of Theorem~\ref{thm:cap}.} Put $a=\sqrt s\ge1$ and $c=\sqrt b\ge1$. We must show
\[\frac{(c^2+t)(1+a^2t)}{(1+t)(c^2+a^2t)}\le\frac{(1+ac)^2}{(a+c)^2}.\]
Both denominators are positive, so the claim is equivalent to
$\Delta:=(1+ac)^2(1+t)(c^2+a^2t)-(a+c)^2(c^2+t)(1+a^2t)\ge0$. Expanding both products in powers of
$t$:
\begin{itemize}
\item at order $t^0$: $c^2[(1+ac)^2-(a+c)^2]=c^2(a^2-1)(c^2-1)$;
\item at order $t^2$: $a^2[(1+ac)^2-(a+c)^2]=a^2(a^2-1)(c^2-1)$;
\item at order $t^1$: $(1+ac)^2(c^2+a^2)-(a+c)^2(1+a^2c^2)=-2ac(a^2-1)(c^2-1)$.
\end{itemize}
Hence $\Delta=(a^2-1)(c^2-1)(a^2t^2-2act+c^2)=(a^2-1)(c^2-1)(at-c)^2\ge0$
(\lean{sharp\_cap\_gap}), with equality iff $t=c/a$. That proves the cap
(\lean{sharp\_stage\_cap}, and in the variables $s,b$, \lean{sharp\_stage\_cap\_sb}) and its
sharpness (\lean{sharp\_stage\_cap\_attained}). For the stage, the odds are $(K_c/K_w)\,g(t_c)/g(t_w)$.
We have $K_c/K_w\le s_0$, and $g(t_w)\ge g(s_0t_c)$ by monotonicity, because $t_w\le s_0t_c$. So the
odds are at most $s_0\,g(t_c)/g(s_0t_c)\le s_0\Gs(s_0,b)$ (\lean{stage\_odds\_quasistatic}). \qed

\paragraph{Proof of Corollary~\ref{cor:cap}.} Put $a=\sqrt s$, $c=\sqrt b$, so $\Gs=((1+ac)/(a+c))^2$.
\begin{enumerate}[label=(\roman*)]
\item $(1+ac)/(a+c)\ge1$ iff $(a-1)(c-1)\ge0$ (\lean{cap\_ge\_one}). It is at most $c$ iff
$1\le c^2$ (\lean{cap\_le\_affinity}), and by symmetry at most $a$ (\lean{cap\_le\_specificity}). At
$c=1$ the ratio is $1$ (\lean{cap\_at\_equilibrium}). Squaring gives $1\le\Gs\le\min(s,b)$ and
$\Gs(s,1)=1$ (\lean{cap\_sq\_bounds}). For $a,c>1$ the first inequality is strict, so $\Gs>1$
(\lean{cap\_sq\_gt\_one}).
\item $(1+a'c)(a+c)-(1+ac)(a'+c)=(a'-a)(c^2-1)\ge0$ for $a'\ge a$ (\lean{cap\_mono},
\lean{cap\_sq\_mono}). As $c\to\infty$, $(1+ac)/(a+c)\to a$, so $\Gs\to s$
(\lean{cap\_tendsto\_specificity}).
\item Let $\phi(c)=\ln\frac{1+ac}{a+c}-\kappa\ln c$ for $c\ge1$, with $\kappa=(a-1)/(a+1)$. Then
$\phi(1)=0$ and
\[\phi'(c)=\frac{a^2-1}{(1+ac)(a+c)}-\frac{a-1}{(a+1)c}\le0\iff(a+1)^2c\le(1+ac)(a+c)\iff a(c-1)^2\ge0.\]
So $\phi\le0$ on $[1,\infty)$, i.e.\ $\ln\Gs=2\ln\frac{1+ac}{a+c}\le2\kappa\ln c=\kappa\ln b$
(\lean{cap\_le\_rpow}). \qed
\end{enumerate}

\paragraph{Proof of Theorem~\ref{thm:speed}.} From the occupancy formula,
$O(\omega)=p_{c^*}/p_{w^*}=R\,(D_w+\omega)/(D_c+\omega)$ with $R=(bk_c+K_cd_c)/(bk_w+K_wd_w)$. This is
monotone in $\omega$, so $O(\omega)$ lies between $O(0)$ and $O(\infty)=R$
(\lean{finite\_speed\_odds}). $O(0)$ is the quasistatic odds, at most $s_0\Gs$ by
Theorem~\ref{thm:cap}. Since $K_\sigma d_\sigma=k_\sigma t_\sigma$, the second terms of $R$ satisfy
$K_cd_c=k_ct_c\le s_0k_wt_w=s_0K_wd_w$, by $k_c\le s_0k_w$ and $t_c\le t_w$; so $R\le s_0\le s_0\Gs$
(\lean{stage\_odds\_any\_speed}). \qed

\paragraph{Proof of Theorem~\ref{thm:floor}.} Write $L=\ln(X/s_0)>0$. (i)~If $n$ stages reach $X$,
then $L\le n\ln\Gs$. Since $\Gs>1$ (Corollary~\ref{cor:cap}), dividing gives $n\ge L/\ln\Gs$
(\lean{stages\_needed}). Since $\Gs\le b$, also $n\ge L/\ln b$ (\lean{stages\_diverge}; both at
once for the cap, \lean{stage\_count\_cap}), and $L/\ln b\to\infty$ as $b\downarrow1$
(\lean{stages\_bound\_tendsto}).
(ii)~Each stage spends at least one fuel molecule ($\ln b$ of work) per accepted monomer, so the work
is at least $n\ln b$. Combining $L\le n\ln\Gs$ with $\ln\Gs\le\kappa\ln b$ (Corollary~\ref{cor:cap})
gives $n\ln b\ge L/\kappa$ (\lean{proofreading\_work\_floor}, \lean{work\_floor\_cap}).
(iii)~$\ln b\to0$ as $b\to1$ (\lean{unproofread\_free}). \qed

\paragraph{The false sharpening.} The bound $G\le1+(\min(s_0,b)-1)x$, with $x$ the fraction of
correct monomers lost, fails in balanced stages: 3, 25 and 11 violations in 60{,}000 samples each at
$(s_0,b)=(8.1,2)$, $(32.3,2)$ and $(32.3,5)$. Re-attachment of waste lets a stage lose few correct
monomers while still gaining. Any finite-$b$ tax must therefore come from the cap, as in
Theorem~\ref{thm:floor}, not from a per-stage loss bound.

\paragraph{Proof of Theorem~\ref{thm:horizon}.}
(i)~Taking logarithms in $(1-\varepsilon)^{kT}\ge1-\delta$ and using $\ln(1-\varepsilon)\le-\varepsilon$
gives $kT\varepsilon\le L$ (\lean{neutral\_odds\_required}); for $\varepsilon>0$ this is
$X=1/\varepsilon-1\ge kT/L-1$ (\lean{neutral\_odds\_lower}). The quantity $\ln b\,(X/s_0)^{1/(s_0-1)}$
is then at least a positive constant times $T^\gamma$, $\gamma=1/(s_0-1)$, and $C\ln T<T^\gamma$
eventually, for every $C$ (\lean{neutral\_template\_work\_dominates}).
(ii)~Bernoulli's inequality gives $(1-\varepsilon)^k\ge1-k\varepsilon\ge q^*$
(\lean{selected\_fidelity\_suffices}).

(iii)~Fix a word and choose the prepared neighbourhood in the proof of the companion's
Proposition~B.3. The transverse doubling occurs in a bounded interval on the good tube. Fix a
time $\tau$ beyond that crossing. The cited concentration and split estimates give probability
at least $1-Ae^{-cM}$ that both sisters return correctly by $\tau$, uniformly over prepared
newborns. Mass $n=0$ is absorbing. Before division $0<n\le2kM$, and each slot's counts $x_i,y_i$
sum over slots to $n$. With $D=kp$, summing the reaction rates gives a bound $RM$ with
\[
R=2k[b+\ell+(1+h)D]+3k^2h/D .
\]
Indeed, the quadratic loss terms sum to at most $(1+h)n^2$ before multiplication by $D/n$,
and the pair inputs total $kh(n+1)/D$ (\lean{shared\_clock\_rate}).
Uniformize the stopped chain at rate $RM$: at a proposal take each possible reaction with
probability equal to its rate divided by $RM$, and otherwise leave the state unchanged. Draw the
original split at the division event. The count of proposals up to $\tau$ is Poisson with mean
$aM=R\tau M$, independent of the discrete proposal chain.

Let $q_M(x,n,y)$ be the probability that after at most $n$ proposals a good division has
occurred from newborn $x$ with tracked newborn $y$. Record a good return permanently, so the
sum over $y$ is nondecreasing in $n$. Choose an integer $B\ge2a$ and stop a cycle after $BM$
proposals. Its failure function $f(n)=1-\sum_y q_M(x,n,y)$ is nonincreasing. If $J$ is the
Poisson count, Markov's inequality gives $\Pr(J>BM)\le aM/(BM+1)\le1/2$.
Thus $\mathbb E f(J)\ge f(BM)/2$ and the capped cycle fails with probability at most
$2Ae^{-cM}$ (\lean{tick\_cutoff\_failure}). The kernel $q_M(x,BM,y)$ carries only good
transitions. Iteration bounds the probability of failure by $2TAe^{-cM}$ without assuming
independent divisions (\lean{clocked\_mission\_budget}). For large $T$, choose
$M=M_0+\lceil2\ln(T)/c\rceil$. The failure bound is then at most $2A/T\le\delta$.
Each proposal uses at most one net fuel molecule. Padding a stopped path with zero-cost ticks
gives work at most $BM\ln b/k$ per scheduled bit-division, even on a failed path
(\lean{tick\_trace\_work}). This is at most $C\ln T$ at fixed parameters.

A successful template mission delivers at least $kT$ correct units. If a paid attempt yields
at most $S$ correct retained units in expectation, delivery on a fraction $1-\delta$ of
missions requires $Su\ge1-\delta$, even if other missions stop early. The discard tax then
gives $u\ln b\ge(1-\delta)\ln b\,(X/s_0)^{1/(s_0-1)}$
(\lean{discard\_mission\_price}). Apply part~(i) with $C/(1-\delta)$ to exceed the entire
compositional budget (\lean{clocked\_neutral\_comparison}). \qed

\section{Proofs for holding and for the laboratory translation}\label{app:assort}

\paragraph{Proof of Theorem~\ref{thm:hk}.} The entropy production rate is a sum of edge terms
$(a-b)\ln(a/b)$, each non-negative (\lean{edge\_term\_nonneg}), so dropping edges can only lower it:
$\dot\Sigma\ge\dot\Sigma_\ell$ (\lean{partial\_ep\_le}). For the interconversion edges, summed over states $i$,
the forward flux is $a_i=\ell x_iP_i$ and, by the bijection hypothesis, the reverse flux of the same
pair of states is $b_i=\ell y_{i'}P_{i'}$, so $\sum_ia_i=\ell\E X$ and $\sum_ib_i=\ell\E Y$. The
log-sum inequality, applied to both terms of $\sum_i(a_i-b_i)\ln(a_i/b_i)$, gives
$\dot\Sigma_\ell\ge(A-B)\ln(A/B)$ with $A=\ell\E X$ and $B=\ell\E Y$ (\lean{mirror\_floor},
\lean{network\_holding\_floor}). Writing $\E X=n(1+r)/2$ and $\E Y=n(1-r)/2$, this equals
$2\ell nr\artanh r$ (\lean{contrast\_form}).
(i)~$W=S+D_1-D_0\ge R\tau-c-D_0$ (\lean{housekeeping\_work}).
(ii)~With $W=0$ this reads $R\tau\le D_0+c$ (\lean{zero\_fuel\_survival}).
(iii)~For the pump, stationarity gives $X/Y=(\ell+\chi b)/(\ell+\chi)$, so
$b-X/Y=\ell(b-1)/(\ell+\chi)$ (\lean{pump\_gap}), which tends to $0$ as $\chi\to\infty$
(\lean{pump\_gap\_tendsto}). \qed

\paragraph{Proof of Proposition~\ref{prop:regimes}.} (i)~Two lines $A_t+B_t\tau$ and $A_c+B_c\tau$ with
$B_t<B_c$ cross at $\tau^*$, and the one with the smaller slope is below after it
(\lean{forced\_after}). (ii)~The same with the roles exchanged (\lean{reversal\_after}); with the
stated slopes and $m\lseq f_{\rm lb}\ln b>0$, $B_c<B_t$ is $k>k_{\rm rev}$ (\lean{reversal\_length}).
\qed

\paragraph{Proof of Corollary~\ref{cor:witness}.} In (b) the expected fuel per faithful bit is
$((91/81)^{48}-1)/(48\cdot(10/91))>50>30$, using the restart count from
Theorem~\ref{thm:template}(iv) and the supplied fuel prices. Each item is a finite computation with explicit
rational bounds on the logarithms and powers involved (\lean{abortion\_witness\_k40},
\lean{specificity\_reversal\_k48}, \lean{fair\_coin\_m17\_fails}). \qed

\paragraph{Proof of Proposition~\ref{prop:eigen}.} (i)~For $\sigma>0$ and $0<\varepsilon<1$,
$\sigma(1-\varepsilon)^L\ge1$ is $\ln\sigma+L\ln(1-\varepsilon)\ge0$, that is $L\le L_{\max}$
(\lean{eigen\_length}). (ii)~Use $\varepsilon\le-\ln(1-\varepsilon)\le\varepsilon/(1-\varepsilon)$, that is
$1/(X+1)\le-\ln(1-\varepsilon)\le1/X$ (\lean{selection\_odds\_bracket}). The per-competitor odds of
the dictionary are $(1-\varepsilon)/(\varepsilon/3)=3X$ (\lean{per\_competitor\_odds}). \qed

\paragraph{Proof of Proposition~\ref{prop:stoich}.} (i)~At steady state, production balances loss:
$J_r=k_dC_A+(\text{other loss})\ge k_dC_A$, and $J_F\ge J_r$ (\lean{stoichiometric\_floor}). (ii)~A
stock $F_0$ consumed at rate at least $k_dC_A$ is exhausted by time $F_0/(k_dC_A)$
(\lean{batch\_lifetime}). \qed

\section{Methods, simulations and routes that failed}\label{app:sims}

\paragraph{Simulations.}
\begin{itemize}
\item \emph{Exact checks.} The detailed-balance checks use exact rational evaluations.
\item \emph{Stochastic simulations.} Gillespie's algorithm, with fixed seeds. The compositional runs
cover $M\in\{16,64,256\}$ at $\lambda\in\{0.75,0.3,0.1\}$. The template runs are 16 tail-law cases,
the abortion and proofreading Monte Carlo, and the fair-coin runs.
\item \emph{Holding and pump runs.} The protocell holding runs use $\tau=10$ with six replicates. The
pump runs cover $\chi=10^{-2}$--$10^4$.
\item \emph{Starvation runs.} Memory is lost by $t=40$ in 67\%, 100\% and 100\% of runs at fuel
fractions $0.8$, $0.6$ and $0.3$. This is slower than a naive $\ln M$ law, because the loss reaction
vanishes as one form reaches a single molecule.
\item \emph{Balanced proofreading stages.} $60{,}000$ random stages per $(s_0,b)$ pair. The rates are
log-uniform over 8--14 decades, and both discriminations are at most $s_0$.
\end{itemize}
All numbers in this paper are regenerated from
the scripts listed in Appendix~\ref{app:lean}.

\paragraph{Regime classification.} In Figure~\ref{fig:famine}, a point is ``template cheaper'' if
the achievable template cost lies below the compositional floor. It is ``composition cheaper'' if the
template lower bound lies above the cost the protocell actually achieves. Otherwise it is undecided.
The kinetic-limit map used in the text replaces $\Gs$ by $s_0$.

\paragraph{Routes that failed.}
\begin{itemize}
\item \emph{Unconstrained compositional optimum}: it erases the bit, so the floor was restated at a
required contrast (Section~\ref{sec:composition}).
\item \emph{``Proofreading costs exactly $\Theta(k\log k)$''}: false, because discarding correct
monomers creates the power-law tax (Theorem~\ref{thm:tax}).
\item \emph{``Longer words force the takeover during growth''}: false; only constant factors differ
(Table~\ref{tab:growth}).
\item \emph{A simple starvation lifetime law}: not supported (above).
\item \emph{A super-exponential near-equilibrium tax}: it rested on the false sharpening of
Appendix~\ref{app:duality}. The correct statement is the $b$-independent floor of
Theorem~\ref{thm:floor}.
\item \emph{Measuring finite-speed gain against the zero-discard baseline}: the baseline itself
depends on speed. Absolute odds against $s_0\Gs$ is the right metric (Theorem~\ref{thm:speed}).
\end{itemize}

\section{Formalization and reproducibility}\label{app:lean}

Every numbered theorem, proposition and corollary of this paper is formalized in Lean~4 with
Mathlib, both at version v4.35.0. The 101 formal statements are in the file
\texttt{Challenge.lean} of the accompanying package, in the namespace \lean{HeredityCost}, without
proofs. The file \texttt{Solution.lean} proves each of them with the identical statement, and the
Lean Comparator checks this with the independent kernels nanoda and con-ron. It also checks that the
proofs use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. There are
no unproved steps. The table lists, for each result of this paper, the declarations that state it.

{\small
\begin{longtable}{@{}>{\raggedright}p{4.2cm}>{\raggedright\arraybackslash}p{10.4cm}@{}}\toprule
Result & Lean declarations (namespace \lean{HeredityCost})\\\midrule\endhead
Theorem~\ref{thm:ledger}(i) & \lean{birth\_balance}, \lean{pairIn\_balance}, \lean{mirror\_balance}, \lean{incorporation\_balance}, \lean{hydrolysis\_balance}\\
Theorem~\ref{thm:ledger}(ii) & \lean{cycle\_ratio\_product}\\
Theorem~\ref{thm:ledger}(iii) & \lean{path\_telescope}\\
Theorem~\ref{thm:ledger}(iv) & \lean{path\_mass}, \lean{comp\_waste\_is\_pairs}\\
Proposition~\ref{prop:ensemble} & \lean{ensemble\_ledger}, \lean{relEnt\_ge\_neg\_log}, \lean{level\_weight\_sum}\\
Theorem~\ref{thm:comp}(i) & \lean{ray\_jF}, \lean{ray\_growth}\\
Theorem~\ref{thm:comp}(ii) & \lean{fuel\_per\_molecule}, \lean{phi\_explicit}, \lean{eta\_pos}, \lean{phi\_diverges}\\
Theorem~\ref{thm:comp}(iii) & \lean{polarization\_floor}, \lean{four\_lt\_floor}, \lean{drive\_floor}\\
Theorem~\ref{thm:comp}(iv) & \lean{K\_lt\_two\_c}, \lean{slope\_pos\_at\_critical}, \lean{unique\_optimal\_growth}, \lean{ell\_zero\_symmetry}\\
Section~\ref{sec:composition}, benchmark & \lean{benchmark\_eta\_phi}\\
Theorem~\ref{thm:mission} & \lean{mission\_copy\_necessity}\\
Theorem~\ref{thm:template}(i) & \lean{tailOdds\_between}\\
Theorem~\ref{thm:template}(ii) & \lean{zero\_order\_velocity\_pos}\\
Theorem~\ref{thm:template}(iii) & \lean{tail\_log\_ratio}, \lean{ep\_per\_unit\_nonneg}, \lean{ep\_per\_unit\_zero}\\
Theorem~\ref{thm:template}(iv) & \lean{abortion\_cost\_identity}, \lean{abortion\_cost\_lower}\\
Theorem~\ref{thm:tax} & \lean{discard\_stage\_gain}, \lean{proofreading\_tax}, \lean{proofreading\_cost\_floor}, \lean{discard\_gain\_le}, \lean{pipeline\_cost\_floor}\\
Proposition~\ref{prop:coin} & \lean{nontrivial\_split\_card}, \lean{fair\_coin\_success}, \lean{assortment\_necessity}, \lean{assortment\_sufficiency}\\
Section~\ref{sec:proofreading}, balanced stage & \lean{stage\_factor\_bounds}, \lean{stage\_factor\_antitone}, \lean{reattach\_forced}, \lean{occupancy\_quasistatic}\\
Theorem~\ref{thm:cap} & \lean{sharp\_cap\_gap}, \lean{sharp\_stage\_cap}, \lean{stage\_odds\_quasistatic}, \lean{sharp\_stage\_cap\_attained}, \lean{sharp\_stage\_cap\_sb}\\
Corollary~\ref{cor:cap}(i) & \lean{cap\_ge\_one}, \lean{cap\_le\_affinity}, \lean{cap\_le\_specificity}, \lean{cap\_at\_equilibrium}, \lean{cap\_sq\_bounds}, \lean{cap\_sq\_gt\_one}\\
Corollary~\ref{cor:cap}(ii) & \lean{cap\_mono}, \lean{cap\_tendsto\_specificity}, \lean{cap\_sq\_mono}\\
Corollary~\ref{cor:cap}(iii) & \lean{cap\_le\_rpow}\\
Theorem~\ref{thm:speed} & \lean{stage\_odds\_any\_speed}, \lean{finite\_speed\_odds}\\
Theorem~\ref{thm:floor}(i) & \lean{stages\_needed}, \lean{stages\_diverge}, \lean{stages\_bound\_tendsto}, \lean{stage\_count\_cap}\\
Theorem~\ref{thm:floor}(ii) & \lean{proofreading\_work\_floor}, \lean{work\_floor\_cap}\\
Theorem~\ref{thm:floor}(iii) & \lean{unproofread\_free}\\
Theorem~\ref{thm:horizon}(i) & \lean{neutral\_odds\_required}, \lean{neutral\_odds\_lower}, \lean{neutral\_template\_work\_dominates}\\
Theorem~\ref{thm:horizon}(ii) & \lean{selected\_fidelity\_suffices}\\
Theorem~\ref{thm:horizon}(iii) & \lean{shared\_clock\_rate}, \lean{tick\_cutoff\_failure}, \lean{clocked\_mission\_budget}, \lean{tick\_trace\_work}, \lean{discard\_mission\_price}, \lean{clocked\_neutral\_comparison}\\
Theorem~\ref{thm:hk} & \lean{mirror\_floor}, \lean{edge\_term\_nonneg}, \lean{network\_holding\_floor}, \lean{contrast\_form}, \lean{partial\_ep\_le}\\
Theorem~\ref{thm:hk}(i) & \lean{housekeeping\_work}\\
Theorem~\ref{thm:hk}(ii) & \lean{zero\_fuel\_survival}\\
Theorem~\ref{thm:hk}(iii) & \lean{pump\_gap}, \lean{pump\_gap\_tendsto}\\
Proposition~\ref{prop:regimes}(i) & \lean{forced\_after}\\
Proposition~\ref{prop:regimes}(ii) & \lean{reversal\_after}, \lean{reversal\_length}\\
Corollary~\ref{cor:witness}(a) & \lean{abortion\_witness\_k40}\\
Corollary~\ref{cor:witness}(b) & \lean{specificity\_reversal\_k48}\\
Corollary~\ref{cor:witness}(c) & \lean{fair\_coin\_m17\_fails}\\
Section~\ref{sec:lab}, dictionary & \lean{per\_competitor\_odds}\\
Proposition~\ref{prop:eigen}(i) & \lean{eigen\_length}\\
Proposition~\ref{prop:eigen}(ii) & \lean{selection\_odds\_bracket}\\
Proposition~\ref{prop:stoich}(i) & \lean{stoichiometric\_floor}\\
Proposition~\ref{prop:stoich}(ii) & \lean{batch\_lifetime}\\\bottomrule
\end{longtable}}

\paragraph{What the formal statements take as given.} Each Lean theorem is about the explicit
quantities written in it. The following steps connect those quantities to the stochastic processes
of the paper. Here they are definitions, hypotheses or remarks, not theorems:
\begin{itemize}
\item the rate table and reference weights $\Pi$ (Theorem~\ref{thm:ledger}(i) checks five reaction
pairs; the path and cycle identities assume the stepwise balance law);
\item the common conditional site-error probability and the restart protocol for
Theorem~\ref{thm:template}(iv), and the unit fuel price and compositional cost benchmark in
Corollary~\ref{cor:witness}(b);
\item the fluid limit (remark after Theorem~\ref{thm:comp});
\item the tail law (the paragraph before Theorem~\ref{thm:template});
\item the ensemble ledger for unbounded stopping times (remark after
Proposition~\ref{prop:ensemble});
\item the copy-number bound of the companion paper~\cite{Mislan2026}, which is the hypothesis of
Theorem~\ref{thm:mission};
\item the fixed-time return estimate and Poisson representation of the physical count process
in Theorem~\ref{thm:horizon}(iii); the cutoff, mission iteration and work comparison are checked;
\item the stationary occupancy of the balanced stage, which defines its odds
(Section~\ref{sec:proofreading});
\item the multiplicative composition of proofreading stages, a hypothesis of
Theorem~\ref{thm:floor};
\item the one-to-one re-indexing of interconversion moves, a hypothesis of Theorem~\ref{thm:hk}.
\end{itemize}
Passages headed \emph{Numerical illustration}, the tables of numerical optima, all simulation
statistics and all literature values are not theorems and are not formalized. Where a Lean theorem
takes a hypothesis, the text states where that hypothesis comes from.

\paragraph{Reproducibility.} The numerical illustrations are regenerated by scripts that check the
detailed-balance relations in exact arithmetic (Theorem~\ref{thm:ledger}), scan the compositional ray
(Section~\ref{sec:composition}), scan the reversible template (Section~\ref{sec:templates}), sample
balanced proofreading stages (Sections~\ref{sec:proofreading} and~\ref{sec:horizon}), simulate the
famine crossover (Section~\ref{sec:famine}), evaluate the laboratory formulas
(Section~\ref{sec:lab}) and draw the figures. They are available from the author.

\fi


\begin{thebibliography}{99}\small
\bibitem{Landauer1961} R.~Landauer, ``Irreversibility and heat generation in the computing process,'' \emph{IBM J. Res. Dev.} \textbf{5}(3), 183--191 (1961). doi:10.1147/rd.53.0183
\bibitem{Bennett1979} C.~H.~Bennett, ``Dissipation-error tradeoff in proofreading,'' \emph{BioSystems} \textbf{11}(2--3), 85--91 (1979). doi:10.1016/0303-2647(79)90003-0
\bibitem{Bennett1982} C.~H.~Bennett, ``The thermodynamics of computation---a review,'' \emph{Int. J. Theor. Phys.} \textbf{21}(12), 905--940 (1982). doi:10.1007/BF02084158
\bibitem{Schnakenberg1976} J.~Schnakenberg, ``Network theory of microscopic and macroscopic behavior of master equation systems,'' \emph{Rev. Mod. Phys.} \textbf{48}(4), 571--585 (1976). doi:10.1103/RevModPhys.48.571
\bibitem{Hopfield1974} J.~J.~Hopfield, ``Kinetic proofreading: a new mechanism for reducing errors in biosynthetic processes requiring high specificity,'' \emph{PNAS} \textbf{71}(10), 4135--4139 (1974). doi:10.1073/pnas.71.10.4135
\bibitem{Ninio1975} J.~Ninio, ``Kinetic amplification of enzyme discrimination,'' \emph{Biochimie} \textbf{57}(5), 587--595 (1975). doi:10.1016/S0300-9084(75)80139-8
\bibitem{Ehrenberg1984} M.~Ehrenberg and C.~G.~Kurland, ``Costs of accuracy determined by a maximal growth rate constraint,'' \emph{Q. Rev. Biophys.} \textbf{17}(1), 45--82 (1984). doi:10.1017/S0033583500005254
\bibitem{Andrieux2008} D.~Andrieux and P.~Gaspard, ``Nonequilibrium generation of information in copolymerization processes,'' \emph{PNAS} \textbf{105}(28), 9516--9521 (2008). doi:10.1073/pnas.0802049105
\bibitem{Sartori2013} P.~Sartori and S.~Pigolotti, ``Kinetic versus energetic discrimination in biological copying,'' \emph{Phys. Rev. Lett.} \textbf{110}(18), 188101 (2013). doi:10.1103/PhysRevLett.110.188101
\bibitem{Sartori2015} P.~Sartori and S.~Pigolotti, ``Thermodynamics of error correction,'' \emph{Phys. Rev. X} \textbf{5}(4), 041039 (2015). doi:10.1103/PhysRevX.5.041039
\bibitem{Murugan2012} A.~Murugan, D.~A.~Huse and S.~Leibler, ``Speed, dissipation, and error in kinetic proofreading,'' \emph{PNAS} \textbf{109}(30), 12034--12039 (2012). doi:10.1073/pnas.1119911109
\bibitem{Ouldridge2017} T.~E.~Ouldridge, C.~C.~Govern and P.~R.~ten~Wolde, ``Thermodynamics of computational copying in biochemical systems,'' \emph{Phys. Rev. X} \textbf{7}(2), 021004 (2017). doi:10.1103/PhysRevX.7.021004
\bibitem{England2013} J.~L.~England, ``Statistical physics of self-replication,'' \emph{J. Chem. Phys.} \textbf{139}(12), 121923 (2013). doi:10.1063/1.4818538
\bibitem{Eigen1971} M.~Eigen, ``Selforganization of matter and the evolution of biological macromolecules,'' \emph{Naturwissenschaften} \textbf{58}(10), 465--523 (1971). doi:10.1007/BF00623322
\bibitem{Kurtz1971} T.~G.~Kurtz, ``Limit theorems for sequences of jump Markov processes approximating ordinary differential processes,'' \emph{J. Appl. Probab.} \textbf{8}(2), 344--356 (1971). doi:10.2307/3211904
\bibitem{Seifert2012} U.~Seifert, ``Stochastic thermodynamics, fluctuation theorems and molecular machines,'' \emph{Rep. Prog. Phys.} \textbf{75}(12), 126001 (2012). doi:10.1088/0034-4885/75/12/126001
\bibitem{Segre2000} D.~Segr\'e, D.~Ben-Eli and D.~Lancet, ``Compositional genomes: prebiotic information transfer in mutually catalytic noncovalent assemblies,'' \emph{PNAS} \textbf{97}(8), 4112--4117 (2000). doi:10.1073/pnas.97.8.4112
\bibitem{Vasas2010} V.~Vasas, E.~Szathm\'ary and M.~Santos, ``Lack of evolvability in self-sustaining autocatalytic networks constraints metabolism-first scenarios for the origin of life,'' \emph{PNAS} \textbf{107}(4), 1470--1475 (2010). doi:10.1073/pnas.0912628107
\bibitem{Duzdevich2021} D.~Duzdevich, C.~E.~Carr, D.~Ding, S.~J.~Zhang, T.~S.~Walton and J.~W.~Szostak, ``Competition between bridged dinucleotides and activated mononucleotides determines the error frequency of nonenzymatic RNA primer extension,'' \emph{Nucleic Acids Res.} \textbf{49}(7), 3681--3691 (2021). doi:10.1093/nar/gkab173
\bibitem{Tjhung2020} K.~F.~Tjhung, M.~N.~Shokhirev, D.~P.~Horning and G.~F.~Joyce, ``An RNA polymerase ribozyme that synthesizes its own ancestor,'' \emph{PNAS} \textbf{117}(6), 2906--2913 (2020). doi:10.1073/pnas.1914282117
\bibitem{Portillo2021} X.~Portillo, Y.-T.~Huang, R.~R.~Breaker, D.~P.~Horning and G.~F.~Joyce, ``Witnessing the structural evolution of an RNA enzyme,'' \emph{eLife} \textbf{10}, e71557 (2021). doi:10.7554/eLife.71557
\bibitem{Adamala2013} K.~Adamala and J.~W.~Szostak, ``Nonenzymatic template-directed RNA synthesis inside model protocells,'' \emph{Science} \textbf{342}(6162), 1098--1100 (2013). doi:10.1126/science.1241888
\bibitem{Zhang2019} W.~Zhang, S.~Pal, A.~Ricardo and J.~W.~Szostak, ``Template-directed nonenzymatic primer extension using 2-methylimidazole-activated morpholino derivatives of guanosine and cytidine,'' \emph{J. Am. Chem. Soc.} \textbf{141}, 12159 (2019). doi:10.1021/jacs.9b06453
\bibitem{LiBreaker1999} Y.~Li and R.~R.~Breaker, ``Kinetics of RNA degradation by specific base catalysis of transesterification involving the 2$'$-hydroxyl group,'' \emph{J. Am. Chem. Soc.} \textbf{121}(23), 5364--5372 (1999). doi:10.1021/ja990592p
\bibitem{WaymentSteele2021} H.~K.~Wayment-Steele et al., ``Theoretical basis for stabilizing messenger RNA through secondary structure design,'' \emph{Nucleic Acids Res.} \textbf{49}(18), 10604--10617 (2021). (Restates the Li--Breaker rate law used here.)
\bibitem{TenaSolsona2017} M.~Tena-Solsona, B.~Rie{\ss}, R.~K.~Gr\"otsch, F.~C.~L\"ohrer, C.~Wanzke, B.~K\"asdorf, A.~R.~Bausch, P.~M\"uller-Buschbaum, O.~Lieleg and J.~Boekhoven, ``Non-equilibrium dissipative supramolecular materials with a tunable lifetime,'' \emph{Nat. Commun.} \textbf{8}, 15895 (2017). doi:10.1038/ncomms15895
\bibitem{Donau2020} C.~Donau, F.~Sp\"ath, M.~Sosson, B.~A.~K.~Kriebisch, F.~Schnitter, M.~Tena-Solsona, H.-S.~Kang, E.~Salibi, M.~Sattler, H.~Mutschler and J.~Boekhoven, ``Active coacervate droplets as a model for membraneless organelles and protocells,'' \emph{Nat. Commun.} \textbf{11}, 5167 (2020). doi:10.1038/s41467-020-18815-9
\bibitem{Mislan2026} M.~Mislan, \emph{From Chemical Heredity to Genetic Templates},
\href{https://hexagonmath.org/2612.00580v1}{Hexagon 2612.00580v1} (2026).
Lean formalization: \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000017&version=1}{Palomar 2026-12-06-000017, version 1}.
\end{thebibliography}
\end{document}